\documentclass[11pt]{amsart}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}

\newcommand{\cF}{\mathcal{F}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cD}{\mathfrak{D}}
\newcommand{\eu}{\phi_{\mathrm E}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Res}{\operatorname{res}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Eb}{\bar E}
\newcommand{\ve}{\varepsilon}

\begin{document}

\hypersetup{pdftitle={Irrationality of two q-analogues of L-values of the wrong parity},pdfauthor={Shawn Krisman}}
\title[Two $q$-$L$-values of the wrong parity]{Irrationality of two $q$-analogues of $L$-values of the wrong parity}

\author{Shawn Krisman}


\begin{abstract}
Let $b\ge2$ be an integer. We prove that the Lambert series
\[
\sum_{k\ge1}\chi_{-3}(k)\,\frac{k}{b^k-1}\qquad\text{and}\qquad\sum_{k\ge1}\chi_{-4}(k)\,\frac{k}{b^k-1}
\]
are irrational, where $\chi_{-3}$ and $\chi_{-4}$ are the nontrivial characters modulo $3$ and $4$. The associated
$q$-series $\sum_n\bigl(\sum_{d\mid n}\chi(d)\,d\bigr)q^n$ carries the odd character on the weighted divisor, so it is an
Eisenstein-type series of weight $2$ with a character of the wrong parity, outside the classical family of Eisenstein
series with character. Earlier results
of this kind (the $q$-Catalan value and its conductor-$3$ analogue) put the character on the complementary divisor.
The proof uses a Hankel determinant with fewer moving poles than rows, built on a functional that evaluates
$1$-jets at the points $\ve^{\pm1}b^{-m}$, where $\ve$ is a primitive root of unity of order $3$ or $4$. The
cyclotomic denominators are bounded by a local analysis at roots of unity. For $\chi_{-3}$ every quantity is exactly
one third of the corresponding quantity for the conductor-$3$ $q$-analogue of $L(2,\chi_{-3})$, and the final
inequality holds with a margin of $0.0190$ in units of $K^3\log b$. For $\chi_{-4}$ the bounds of this type do not
suffice. Two local improvements close the gap. At odd orders every entry of the determinant has at most a simple pole,
which caps the local exponent at $K$; the cluster part of the bound, which needs the symmetry $y\mapsto1/y$, is the
same as for $\chi_{-3}$. At orders $\equiv2\bmod4$ a vanishing period sum shows that there is no pole at all. The cubic
constant then has an exact closed form, and the margin is $0.0032$.
\end{abstract}

\maketitle

% ===========================================================================
\section{Introduction}\label{sec:intro}
% ===========================================================================

Let $\chi_{-3}$ and $\chi_{-4}$ be the nontrivial Dirichlet characters modulo $3$ and $4$: $\chi_{-3}(n)=1,-1,0$ for
$n\equiv1,2,0\pmod3$, and $\chi_{-4}(n)=1,0,-1,0$ for $n\equiv1,2,3,0\pmod4$. For an integer $b\ge2$ put
\[
D_{-3}(b)=\sum_{k\ge1}\chi_{-3}(k)\,\frac{k}{b^k-1},\qquad D_{-4}(b)=\sum_{k\ge1}\chi_{-4}(k)\,\frac{k}{b^k-1}.
\]

\begin{theorem}\label{thm:D3}
For every integer $b\ge2$ the number $D_{-3}(b)$ is irrational.
\end{theorem}

\begin{theorem}\label{thm:D4}
For every integer $b\ge2$ the number $D_{-4}(b)$ is irrational.
\end{theorem}

Numerically, $D_{-3}(2)=0.4677237847769128790601\ldots$, $D_{-3}(3)=0.2814342626661724146147\ldots$,
$D_{-4}(2)=0.6910702400426365743794\ldots$ and $D_{-4}(3)=0.4024767464213705304238\ldots$.

Let $\chi\in\{\chi_{-3},\chi_{-4}\}$ and let $f\in\{3,4\}$ be its conductor. Put
\[
R_0(x)=\sum_{k\ge1}\chi(k)x^k,\qquad R(x)=\sum_{k\ge1}\chi(k)\,k\,x^k=x\,R_0'(x).
\]
Then $R_0(x)=x/(1+x+x^2)$ and $R(x)=x(1-x^2)/(1+x+x^2)^2$ for $\chi_{-3}$, and $R_0(x)=x/(1+x^2)$ and
$R(x)=x(1-x^2)/(1+x^2)^2$ for $\chi_{-4}$. Expanding $1/(b^k-1)=\sum_{m\ge1}b^{-km}$ and exchanging the sums (the double
series converges absolutely) gives
\begin{equation}\label{eq:forms}
D_\chi(b)=\sum_{m\ge1}R(b^{-m})=\sum_{N\ge1}\frac{\sigma(N)}{b^N},\qquad \sigma(N)=\sum_{k\mid N}\chi(k)\,k,
\end{equation}
and, multiplying the terms of the middle sum by $b^{2m}/b^{2m}$,
\[
D_{-3}(b)=\sum_{m\ge1}\frac{b^m-b^{-m}}{(b^m+1+b^{-m})^2},\qquad
D_{-4}(b)=\sum_{m\ge1}\frac{b^m-b^{-m}}{(b^m+b^{-m})^2}.
\]

\subsection*{Wrong parity}
With $q=1/b$, $D_\chi(b)=\sum_k\chi(k)\,k\,q^k/(1-q^k)$ is the value at $q=1/b$ of the twist by $\chi$ of the
$q$-zeta value $\zeta_q(2)=\sum_kk\,q^k/(1-q^k)$ in the normalisation of \cite{KRZ06}, the character being attached to
the summation variable $k$. We call it a $q$-analogue of an $L$-value in this formal sense; we do not discuss the limit
$q\to1$. By \eqref{eq:forms} its $q$-expansion coefficient is $\sigma(N)=\sum_{k\mid N}\chi(k)k$: the character sits on
the \emph{weighted} divisor. The classical Eisenstein series of weight $k$ with character, whose coefficients are
$\sum_{d\mid n}\psi(n/d)\varphi(d)d^{k-1}$, are defined as modular forms under the parity condition
$(\psi\varphi)(-1)=(-1)^k$ (see \cite[Chapter~4]{DS05}). Here $(\psi,\varphi)=(1,\chi)$, $k=2$ and $\chi$ is odd, so the
generating series is of the wrong parity: it lies outside that classical family. Nesterenko's theorem \cite{Nes96},
which gives transcendence for values of quasi-modular forms at algebraic $q$, is not known to apply to these numbers. In
the right parity it does apply: Hamieh and Murty \cite{HM16} prove that $\sum_{n\ge1}\bigl(\sum_{d\mid n}\chi(n/d)d^{k-1}\bigr)q^n$ is transcendental for
algebraic $q$, $0<|q|<1$, when $\chi$ is primitive and $\chi(-1)=(-1)^k$.

The other natural twist puts the character on the co-divisor:
\[
\sum_{n\ge1}\chi(n)\frac{q^n}{(1-q^n)^2}=\sum_{N\ge1}\Bigl(\sum_{d\mid N}\chi(N/d)\,d\Bigr)q^N .
\]
For $\chi_{-4}$ this is the $q$-analogue $\beta_q(2)$ of Catalan's constant in the family
$\beta_q(s)$ of Jouhet and Mosaki \cite{JM11}, who proved that at least one of $\beta_q(2),\beta_q(4),\dots,\beta_q(20)$
is irrational when $1/q$ is an integer other than $\pm1$. The co-divisor series is also of the wrong parity in weight $2$
($\chi$ odd, weight even); the two families differ in which divisor carries the character. The irrationality of
$\beta_{1/p}(2)$ for every integer $p\ge2$ is proved in \cite{UPLC} (unrefereed and AI-assisted, with a complete Lean
formalisation), by a moving-pole Hankel determinant that goes back to \cite{UPL} (the value $\zeta_{1/p}(3)$). The
conductor-$3$ counterpart, $\sum_n\chi_{-3}(n)q^n/(1-q^n)^2\notin\QQ$ at $q=1/b$, is the theorem of \cite{KriX3},
which we refer to as Theorem X3. Extending the method of \cite{KriX3} to Pisot and Salem bases, \cite{TH644}
(unrefereed, AI-generated) shows that the same number lies outside $\QQ(b)$ for every Pisot or Salem number $b$. At real quadratic units there are results for $\chi_{-4}$ with Lucas-type denominators
\cite{TH639,TH942} (unrefereed, AI-generated). All of these put the character on the co-divisor. Our own earlier work
\cite{Kri26,KriL,KriB} treats the trivial character in weight $3$.

We know of no earlier irrationality result for a $q$-analogue of an $L$-value with the character on the weighted divisor.
(We searched the web, arXiv, GitHub and the Hexagon preprint server for $D_{-3}$, $D_{-4}$ and the digit strings above,
in December~2026, but not MathSciNet.)

For other $q$-analogues with $1/q\in\ZZ$: $\zeta_q(1)$ and $\zeta_q(2)$ are irrational \cite{Bor91,PVA07}, and for the
odd values of $\zeta_q$ there are dimension estimates \cite{KRZ06,JM10}.

\subsection*{The method}
The proof follows the architecture of \cite{KriX3}, which itself adapts \cite{UPLC}: a $K\times K$ Hankel determinant
$\Delta_K(X)$, polynomial in $X$, whose entries are values of a linear functional on rational functions with
$M=\lfloor\lambda K\rfloor$ moving poles. If $D_\chi(b)$ were rational, a suitable multiple of $\Delta_K(D_\chi(b))$
would be a nonzero integer of absolute value less than $1$. The new ingredient is the functional
\[
L(h)=\sum_{m\ge1}(\Theta h)(q^m),\qquad\Theta s^k=\chi(k)\,k\,s^k,
\]
which evaluates $1$-jets of $h$ at the points $\ve^{\pm1}q^m$, $\ve$ a primitive $f$-th root of unity (Section~\ref{sec:construction}).
Its nodes move with period $1$ in $m$, and the poles of the determinant are $b^a$, $1\le a\le M$, where \cite{KriX3} has
$b^{3a}$. Four estimates enter, in
units of $K^3\log b$:
\begin{center}
\small
\begin{tabular}{lllll}
\toprule
 & general $\lambda$ & $\chi_{-3}$, $\lambda=\frac78$ & $\chi_{-4}$, $\lambda=\frac45$ & \\
\midrule
real decay & $-\frac1{12}$ & $-0.0833333$ & $-0.0833333$ & \S\ref{sec:decay}\\
$b$-adic content & $-\frac12\lambda^2$ & $-0.3828125$ & $-0.32$ & \S\ref{sec:badic}\\
cyclotomic & $+C(\lambda)$ & $+0.4470961$ & $+0.4001241$ & \S\S\ref{sec:cyclo}--\ref{sec:size}\\
nonvanishing & inf.\ many $K$ & & & \S\ref{sec:nonvan}\\
\midrule
total & & $-0.0190497$ & $-0.0032093$ & \\
\bottomrule
\end{tabular}
\end{center}

For $\chi_{-3}$ the local bounds at roots of unity are those of \cite{KriX3} with the two residue classes modulo $3$
interchanged: the tails have double poles at orders $d$ divisible by $3$ and the moments simple poles at orders prime
to $3$, the reverse of \cite{KriX3}. Every term then scales by exactly $\frac13$: the decay ($-\frac14\to-\frac1{12}$),
the content, and the cyclotomic constant, $C_{D_{-3}}(\lambda)=\frac13C_{X3}(\lambda)$ (Proposition~\ref{prop:CD3}, Remark~\ref{rem:X3third}). So
the margin is one third of the margin $0.0571$ of \cite{KriX3}.

For $\chi_{-4}$ the same bounds do not suffice: the tails stay polar up to order $4M$, and with the bounds of
\cite{KriX3} the cost exceeds the budget for every $\lambda$ (Remark~\ref{rem:X3typeD4}). Two local improvements close
the gap. At odd orders every entry of the determinant, in a suitable basis, has at most a simple pole, so the local
exponent is at most $K$; this cap uses no symmetry. The cluster part of the odd-order bound does need the symmetry: we
prove it with the double-zero residue argument that \cite{UPLC} uses at orders divisible by $4$ for $\beta_{1/p}(2)$ (a
paper argument there, not part of its Lean proof), the double zero coming from $R_0(1/y)=R_0(y)$
(Corollary~\ref{cor:dz}). For $M\le K$ this reproduces exactly the cluster cost of \cite{KriX3}, which the periodicity
argument used for $\chi_{-3}$ also gives; so the gain at odd orders comes from the cap, not from the double zero
(Remark~\ref{rem:buys}). At orders $\equiv2\bmod4$ every piece is regular, and a vanishing period sum shows that the
determinant has no pole at all (Proposition~\ref{prop:caseC}). At $\lambda=\frac45$ the cap gains about $0.013$ and
the orders $\equiv2\bmod4$ about $0.0036$ over the bounds of \cite{KriX3}. The cyclotomic constant is
then an exact expression in $\pi^2$ (Proposition~\ref{prop:CD4}), and the margin at $\lambda=\frac45$ is
$-0.0032093\ldots$; it is negative as soon as $\pi^2>11675512/1192725=9.7889\ldots$.

\subsection*{Organisation}
Section~\ref{sec:construction} defines the functional and the determinant for both characters.
Sections~\ref{sec:decay}--\ref{sec:badic} prove the real decay, the nonvanishing and the $b$-adic content.
Section~\ref{sec:cyclo} bounds the cyclotomic denominators: case A (orders divisible by $f$) for both characters, case
B (orders prime to $3$) for $\chi_{-3}$, and cases B (odd orders) and C (orders $\equiv2\bmod4$) for $\chi_{-4}$.
Section~\ref{sec:size} computes the cubic constants, and Section~\ref{sec:proof} assembles the proofs.
Section~\ref{sec:remarks} contains controls and numerical checks.

% ===========================================================================
\section{The construction}\label{sec:construction}
% ===========================================================================

Throughout, $b\ge2$ is an integer, $q=1/b$, $\chi\in\{\chi_{-3},\chi_{-4}\}$ has conductor $f\in\{3,4\}$, and
$\ve=e^{2\pi i/f}$, so $\ve=\omega=e^{2\pi i/3}$ for $\chi_{-3}$ and $\ve=i$ for $\chi_{-4}$. Then
\begin{equation}\label{eq:chi}
\chi(k)=\frac{\ve^k-\ve^{-k}}{\ve-\ve^{-1}}\qquad(k\in\ZZ),
\end{equation}
with $\ve-\ve^{-1}=i\sqrt3$ or $2i$.
The denominator of $R$ is $\Phi_f(x)^2$, with $\Phi_3=1+x+x^2$ and $\Phi_4=1+x^2$, and $R$ has double poles exactly at the
two primitive $f$-th roots of unity $\ve^{\pm1}$. We write $\theta=s\,\frac d{ds}$. The key symmetries are
\begin{equation}\label{eq:sym}
R_0(1/y)=R_0(y),\qquad R(1/y)=-R(y),\qquad R(1)=R(-1)=0,
\end{equation}
and $R_0(1)=1/\Phi_f(1)$ ($=\frac13$ or $\frac12$).
Let $\xi=D_\chi(b)=\sum_{m\ge1}R(q^m)$ and
\[
S_a=\sum_{m=1}^aR(q^m)\in\QQ\qquad(a\ge0).
\]
The integers $K\ge2$ (the size of the determinant) and $1\le M\le K$ (the number of poles) are parameters; from
Section~\ref{sec:size} on, $M=\lfloor\lambda K\rfloor$ with $\lambda=\frac78$ for $\chi_{-3}$ and $\lambda=\frac45$ for
$\chi_{-4}$. The standing assumption $M\le K$ is used in Section~\ref{sec:cyclo}. Let $h_m$ be the complete homogeneous
symmetric polynomial of degree $m$ ($h_0=1$, $h_m=0$ for $m<0$).

For $h$ analytic on a neighbourhood of $|s|\le q$, write $h=\sum_kh_ks^k$ and put
\[
(\Theta h)(x)=\sum_{k\ge1}\chi(k)\,k\,h_kx^k,\qquad L(h)=\sum_{m\ge1}(\Theta h)(q^m).
\]
The sum converges absolutely, since $\sum_m|(\Theta h)(q^m)|\le\sum_{k\ge1}k|h_k|q^k/(1-q^k)$. By \eqref{eq:chi},
\begin{equation}\label{eq:jets}
(\Theta h)(x)=\frac{(\theta h)(\ve x)-(\theta h)(\ve^{-1}x)}{\ve-\ve^{-1}},
\end{equation}
so $L(h)$ depends only on the $1$-jets of $h$ at the nodes $\ve^{\pm1}q^m$, $m\ge1$, all of which lie in $|s|\le q$.

\begin{lemma}\label{lem:moments}
\textup{(i)} $L(s^k)=\nu_k:=\chi(k)\,k\,q^k/(1-q^k)=\chi(k)\,k/(b^k-1)$ for $k\ge0$; in particular $\nu_0=0$.
\textup{(ii)} $L\bigl(1/(1-q^as)\bigr)=\xi-S_a$ for $a\ge0$.
\end{lemma}
\begin{proof}
(i) $\sum_mq^{km}=q^k/(1-q^k)$. (ii) $\Theta\bigl(\sum_kq^{ak}s^k\bigr)$ evaluated at $q^m$ is $R(q^{a+m})$; sum over
$m\ge1$.
\end{proof}

Let $D_M(s)=\prod_{a=1}^M(1-q^as)$; its zeros $r_a=q^{-a}=b^a$ lie outside $|s|\le q$. Let $X$ be an indeterminate and
$L_X$ the linear map with $L_X(s^k)=\nu_k$ and $L_X\bigl(1/(1-q^as)\bigr)=X-S_a$, extended to $P/D_M$, $P$ a
polynomial, through the partial fraction decomposition. Put
\[
\Delta_K(X)=\det\bigl[L_X(s^{i+j}/D_M)\bigr]_{0\le i,j<K}\in\QQ[X].
\]
By Lemma~\ref{lem:moments}, $\Delta_K(\xi)=\det[L(s^{i+j}/D_M)]$. The matrix of $X$-coefficients is
$\sum_a\beta_au_au_a^{\mathsf T}$ with $u_a=(r_a^i)_i$, of rank at most $M$, so $\deg\Delta_K\le M$.

\subsection*{The formal parameter}
Replacing $q$ by an indeterminate $\tau$ gives rational functions of $\tau$: $r_a=\tau^{-a}$,
$\nu_k=\chi(k)k\tau^k/(1-\tau^k)$, $S_a=\sum_{n\le a}R(\tau^n)$. Let $\Delta_{K,\tau}(X)\in\QQ(\tau)[X]$ be the resulting
polynomial; $\Delta_K(X)$ is its value at $\tau=1/b$.

\begin{lemma}\label{lem:ring}
The coefficients of $\Delta_{K,\tau}(X)$ lie in $\ZZ[\tau,\tau^{-1},\Phi_d(\tau)^{-1}:d\ge1]$. The only denominators
other than powers of $\tau$ are divisors of
\begin{itemize}
\item $1-\tau^c$, $1\le c\le M-1$ (differences of poles);
\item $1-\tau^k$, $1\le k\le2K-2-M$, $\chi(k)\ne0$ (moments);
\item $\Phi_f(\tau^n)^2$, $1\le n\le M$ (tails $R(\tau^n)=\tau^n(1-\tau^{2n})/\Phi_f(\tau^n)^2$).
\end{itemize}
\end{lemma}
\begin{proof}
The leading coefficient of $D_M$ in $s$ is $\pm\tau^{M(M+1)/2}$, a unit of $\ZZ[\tau^{\pm1}]$, so the quotient of $s^k$
by $D_M$ has coefficients in $\ZZ[\tau^{\pm1}]$ and degree $\le k-M\le2K-2-M$; it is the polynomial part. The partial
fractions are
\[
\frac{s^k}{D_M(s)}=(\text{quotient})+\sum_{a=1}^M\frac{A_a}{1-\tau^as},\qquad
A_a=\frac{\tau^{-ak}}{\prod_{a'\ne a}(1-\tau^{a'-a})},
\]
and $1-\tau^{-c}=-\tau^{-c}(1-\tau^c)$. Hence $L_X(s^k/D_M)=\sum_j(\text{quotient})_j\,\nu_j+\sum_aA_a(X-S_a)$. The $A_a$
give the first item, the moments $\nu_j$ the second, and $X-S_a$, $a\le M$, the third. The determinant is a polynomial
in the entries.
\end{proof}

% ===========================================================================
\section{Real decay}\label{sec:decay}
% ===========================================================================

\begin{proposition}\label{prop:decay}
For every $b\ge2$, $K\ge1$ and $M\ge0$,
\begin{gather*}
\log|\Delta_K(\xi)|\le-2\Bigl(\sum_{j<K}a_j\Bigr)\log b+\frac32K(K-1)\log2+K\log\bigl(\tfrac{16}3K^{3/2}\bigr),\\
2\sum_{j<K}a_j\ge\frac{K^3-K}{12},
\end{gather*}
with $a_j$ as below. In particular $\log|\Delta_K(\xi)|\le-\frac{K^3-K}{12}\log b+O(K^2)$, where the $O(K^2)$ term is
$\frac32K^2\log2+O(K\log K)$, independent of $b$ and $M$.
\end{proposition}

\begin{proof}
\emph{Root list.} For $u\ge1$ put $m(u)=\lceil u/4\rceil$ and $\varrho_u=\ve\,q^{m(u)}$ for odd $u$,
$\varrho_u=\ve^{-1}q^{m(u)}$ for even $u$. Level $m$ thus contributes $\ve q^m,\ve^{-1}q^m,\ve q^m,\ve^{-1}q^m$. Put
$B_j(s)=\prod_{u\le j}(s-\varrho_u)$, monic of degree $j$. Then $B_{4m}(s)=\prod_{u\le m}(s-\ve q^u)^2(s-\ve^{-1}q^u)^2$,
a real polynomial. Let $a_j=\sum_{u\le j}m(u)$, so $|\prod_{u\le j}\varrho_u|=q^{a_j}$.

\emph{Change of basis.} Extend $L$ to complex coefficients. The change of basis $s^j\mapsto B_j$ is unitriangular, so
$\Delta_K(\xi)=\det[L(B_iB_jW)]$ with $W=1/D_M$.

\emph{Vanishing levels.} Let $R'=\lfloor\max(i,j)/4\rfloor+1$. For $m<R'$ the longer of $B_i,B_j$ contains
$(s-\ve q^m)^2(s-\ve^{-1}q^m)^2$, so the $1$-jet of $B_iB_jW$ vanishes at $\ve^{\pm1}q^m$ and these levels contribute
$0$ to $L$, by \eqref{eq:jets}.

\emph{Root bounds.} Let $m\ge R'$ and $s=\ve^{\pm1}q^m$. Every root $\varrho=\varrho_u$ of $B_i$ or $B_j$ has
$m(u)\le\lceil\max(i,j)/4\rceil\le R'\le m$, so $|s|\le|\varrho|$, $|s-\varrho|\le2|\varrho|$ and
$|s|/|\varrho|\le q^{m-R'}$.

\emph{The weight.} On $|s|\le q\le\frac12$ we have $|1-q^as|\ge1-q^{a+1}$, so $|W(s)|\le C_W:=\prod_{a\ge2}(1-2^{-a})^{-1}
<1.7314$, and $|\theta W/W|=|\sum_aq^as/(1-q^as)|\le\sigma_b|s|$ with $\sigma_b=\sum_{a\ge1}q^a/(1-q^{a+1})\le
q/((1-q)(1-q^2))\le\frac43$. Both bounds hold uniformly in $M\ge0$.

\emph{Leibniz.} Write the $i+j$ linear factors of $B_iB_j$ as $s-\varrho_t$. Then $\theta(B_iB_jW)$ is the sum of the
$i+j$ terms $s\prod_{t'\ne t}(s-\varrho_{t'})W$ and the term $B_iB_j\,\theta W$. At $s=\ve^{\pm1}q^m$, $m\ge R'$, a term
of the first kind is at most $(|s|/|\varrho_t|)2^{i+j-1}q^{a_i+a_j}C_W\le q^{m-R'}2^{i+j-1}q^{a_i+a_j}C_W$, and the last
term is at most $2^{i+j}q^{a_i+a_j}C_W\sigma_b|s|\le2^{i+j}q^{a_i+a_j}C_W\sigma_bq\cdot q^{m-R'}$. So
\[
|(\theta(B_iB_jW))(s)|\le C_W\Bigl(\frac{i+j}2+\sigma_bq\Bigr)2^{i+j}q^{a_i+a_j}q^{m-R'}.
\]

\emph{Entry bound.} By \eqref{eq:jets}, $|(\Theta h)(q^m)|\le\frac2{|\ve-\ve^{-1}|}\max_\pm|(\theta h)(\ve^{\pm1}q^m)|$,
with $\frac2{|\ve-\ve^{-1}|}=\frac2{\sqrt3}$ or $1$. Summing over $m\ge R'$ ($\sum q^{m-R'}\le2$) and using $C_W<1.7314$,
$\sigma_bq\le\frac23$ and $\frac{i+j}2+\frac23\le\frac23(i+j+1)$,
\[
|L(B_iB_jW)|\le\frac83(i+j+1)\,2^{i+j}q^{a_i+a_j}.
\]

\emph{Hadamard.} $\Delta_K(\xi)=q^{2\sum_{j<K}a_j}\det[f_{ij}]$ with $f_{ij}=q^{-a_i-a_j}L(B_iB_jW)$, and
$|f_{ij}|\le\frac83(2K-1)2^{i+j}\le\frac{16}3K\,2^{i+K-1}$. Row $i$ has Euclidean norm at most
$\sqrt K\cdot\frac{16}3K\,2^{i+K-1}$, so $|\det f|\le(\frac{16}3K^{3/2})^K2^{\sum_{i<K}(i+K-1)}=(\frac{16}3K^{3/2})^K2^{3K(K-1)/2}$.

\emph{Exponents.} $m(u)\ge u/4$ gives $a_j\ge j(j+1)/8$, and $2\sum_{j<K}a_j\ge\sum_{j<K}j(j+1)/4=(K^3-K)/12$.
\end{proof}

\begin{remark}
The constants above are those for $\chi_{-3}$; for $\chi_{-4}$ the same computation applies verbatim, since
$2/|\ve-\ve^{-1}|=1<2/\sqrt3$. Measured values of
$\log|\Delta_K(\xi)|/(K^3\log b)$ always lie below $-(K^3-K)/(12K^3)$: for $\chi_{-3}$, $b=2$, $K=52$, $M=45$ the value is
$-0.09165$; for $\chi_{-4}$, $b=2$, it is $-0.1009$ at $K=24$ and $-0.0917$ at $K=48$. They hardly depend on $M$.
[Numerical]
\end{remark}

% ===========================================================================
\section{Nonvanishing}\label{sec:nonvan}
% ===========================================================================

In this section $M=M_K$ depends on $K$, with
\begin{equation}\label{eq:MK}
M_K\le M_{K+1}\le M_K+2,\qquad K-M_K\to\infty,
\end{equation}
for instance $M_K=\lfloor7K/8\rfloor$ or $\lfloor4K/5\rfloor$.

\begin{proposition}\label{prop:nonvan}
Under \eqref{eq:MK}, $\Delta_K(\xi)\ne0$ for infinitely many $K$.
\end{proposition}

The argument is that of \cite[Section~4]{KriX3}, going back to \cite{KriL}; only the poles of the generating function
change. Let
\[
\cF(z)=L\Bigl(\frac1{z-s}\Bigr)=\sum_{k\ge0}\nu_kz^{-k-1}=\frac1z\sum_{m\ge1}R\Bigl(\frac{q^m}z\Bigr)\qquad(|z|>q).
\]
$R(y)$ has double poles exactly at $y=\ve^{\pm1}$, and its numerator $y(1-y^2)$ does not vanish there. So $\cF$ extends
to a meromorphic function on $\CC\setminus\{0\}$ with a pole of order exactly $2$ at every point $\ve^{\mp1}q^m$,
$m\ge1$: these points are distinct (different moduli), each occurs in exactly one term, and the sum converges locally
uniformly away from $0$ and the poles. There are infinitely many poles, so $\cF$ is not rational. At infinity
$\cF(z)=O(z^{-2})$, since $\nu_0=0$.

\begin{proof}[Proof of Proposition~\ref{prop:nonvan}]
Write $D_K^\ast=D_{M_K}$ and $x_a=b^a$ for its zeros.

\emph{Step 1.} Suppose $\Delta_K(\xi)=0$. A kernel vector gives a polynomial $Q_K\ne0$ of degree $\le K-1$ with
$L(s^iQ_K/D_K^\ast)=0$ for $0\le i<K$. Put $R_K(z)=L\bigl(Q_K(s)/((z-s)D_K^\ast(s))\bigr)=O(z^{-K-1})$ and
$T_K(z)=L_s\bigl([Q_K(z)D_K^\ast(s)-D_K^\ast(z)Q_K(s)]/((z-s)D_K^\ast(s))\bigr)$, a polynomial in $z$. Then
$E_K:=\cF Q_K-T_K=D_K^\ast R_K=O(z^{M_K-K-1})$, and $E_K(x_a)=0$ for $a\le M_K$, because $R_K$ is finite at $x_a$
($s\mapsto Q_K(s)/((x_a-s)D_K^\ast(s))$ has its poles at $|s|\ge b>q$).

\emph{Step 2.} Suppose $\Delta_K(\xi)=\Delta_{K+1}(\xi)=0$. Then $V=T_{K+1}Q_K-T_KQ_{K+1}=Q_{K+1}E_K-Q_KE_{K+1}$ is a
polynomial of degree $\le M_K-1$ vanishing at $x_1,\dots,x_{M_K}$, so $V=0$. (Degree: $Q_{K+1}E_K=O(z^{M_K-1})$ and
$Q_KE_{K+1}=O(z^{M_{K+1}-3})$, and $M_{K+1}-3\le M_K-1$ by \eqref{eq:MK}; the zeros: $E_{K+1}(x_a)=0$ for
$a\le M_{K+1}$, and $M_{K+1}\ge M_K$.)

\emph{Step 3.} Suppose $\Delta_K(\xi)=0$ for all $K\ge K_0$. Then all $T_K/Q_K$ equal one reduced fraction $T/Q$,
$Q_K=U_KQ$, and $E:=\cF Q-T\ne0$ since $\cF$ is not rational. From $U_KE=E_K=O(z^{M_K-K-1})$ and $K-M_K\to\infty$ we get
$\deg U_K<0$ for large $K$, which is impossible.
\end{proof}

\begin{remark}
$\Delta_K(\xi)\ne0$ in every case computed: for $\chi_{-3}$, $b=2$, $K\le52$ and $b=3$, $K\le24$; for $\chi_{-4}$, $b=2$,
$K\le52$ and $b=3$, $K\le40$; many $M$. [Numerical]
\end{remark}

% ===========================================================================
\section{The \texorpdfstring{$b$}{b}-adic content}\label{sec:badic}
% ===========================================================================

Put $\kappa=b^{M(M+1)/2}=\prod_{a=1}^Mr_a$.

\begin{proposition}\label{prop:badic}
For every prime $p\mid b$, $\Delta_K(X)\in\kappa^{K-1}\ZZ_{(p)}[X]$.
\end{proposition}

The idea is that of \cite{UPLC} and \cite[Section~5]{KriX3}: by the symmetry $R(1/y)=-R(y)$ the partial sums $S_a$ are
also partial sums of a $p$-adically convergent series, and after a translation of $X$ the tails become power series in
the poles $r_a$. The sign in \eqref{eq:sym} (in \cite{KriX3} the symmetry is $g(1/y)=g(y)$) changes nothing.

\begin{proof}
Work in $\QQ_p$, where $|b|_p<1$.

\emph{The matrix.} Let $F(s)=\prod_{a\le M}(s-r_a)$. Then $D_M=(-1)^MF/\kappa$, so
$\Delta_K=((-1)^M\kappa)^K\det[T_{i+j}(X)]$ with $T_k(X)=L_X(s^k/F)$. We have
\[
\frac{s^k}F=\sum_{j=0}^{k-M}h_{k-M-j}(r)\,s^j+\sum_{a=1}^M\frac{r_a^k}{F'(r_a)(s-r_a)},\qquad
L_X\Bigl(\frac1{s-r_a}\Bigr)=-\frac{X-S_a}{r_a}.
\]

\emph{The tails.} By \eqref{eq:sym}, $S_a=-\sum_{m\le a}R(b^m)$, and $R(b^m)=b^m(1-b^{2m})/\Phi_f(b^m)^2\in
b^m\ZZ_{(p)}$. So $\xi_p:=-\sum_{m\ge1}R(b^m)$ converges in $\ZZ_p$. Put $Y=X-\xi_p$. Since $R(y)=\sum_k\chi(k)ky^k$ also
holds $p$-adically for $|y|_p<1$ (an identity in $\ZZ[[y]]$),
\[
X-S_a=Y-\sum_{N\ge1}R(r_ab^N)=Y-\sum_{k\ge1}\chi(k)\,k\,\frac{b^k}{1-b^k}\,r_a^k=Y+r_a\Gamma(r_a),
\]
with $\Gamma(r)=\sum_{n\ge0}\gamma_nr^n$, $\gamma_n=-\chi(n+1)(n+1)b^{n+1}/(1-b^{n+1})\in\ZZ_{(p)}$. (The double series
has terms of $p$-adic size $|b^{(a+N)k}|_p\to0$, so it may be rearranged.)

\emph{Two residue identities.} $\sum_ar_a^m/F'(r_a)=h_{m-M+1}(r)$ for $m\ge0$, and $\sum_a1/(r_aF'(r_a))=-1/F(0)=
-(-1)^M/\kappa$.

\emph{The entries.} With $\nu_j=\chi(j)j/(b^j-1)\in\ZZ_{(p)}$ and $h_m(r)\in\ZZ$, $|h_m(r)|_p\le|b|_p^m$:
\begin{align*}
T_k&=\sum_jh_{k-M-j}(r)\nu_j-Y\,h_{k-M}(r)-\sum_{n\ge0}\gamma_nh_{k+n-M+1}(r)\qquad(k\ge1),\\
T_0&=(-1)^M\frac Y\kappa-\sum_{n\ge0}\gamma_nh_{n-M+1}(r),
\end{align*}
so $T_k\in\ZZ_p[Y]$ for $k\ge1$ and $T_0\in\kappa^{-1}\ZZ_p[Y]$.

\emph{Conclusion.} Only the $(0,0)$ entry is non-integral, by one factor $\kappa^{-1}$, and the determinant is linear
in that entry. So $\det[T_{i+j}]\in\kappa^{-1}\ZZ_p[Y]$ and $\Delta_K\in\kappa^{K-1}\ZZ_p[Y]=\kappa^{K-1}\ZZ_p[X]$, as
$\xi_p\in\ZZ_p$. The coefficients are rational, and $\QQ\cap\ZZ_p=\ZZ_{(p)}$.
\end{proof}

The content is $(K-1)\frac{M(M+1)}2\log b=(\frac{\lambda^2}2+o(1))K^3\log b$. Along $M=\lfloor\lambda K\rfloor$ the bound
is attained in most cases tested. For $\chi_{-3}$ ($M=\lfloor7K/8\rfloor$) the minimum of $v_p$ over the coefficients of
$\Delta_K(X)$ equals $(K-1)\frac{M(M+1)}2v_p(b)$ exactly at every prime $p\mid b$ tested, including $p=2$ ($b=2$ with $K=4,6,\dots,24$ and
$28$; $b=6$ with $K=8,12,16,20$; $b=10$ with $K=10,15$). For $\chi_{-4}$ ($M=\lfloor4K/5\rfloor$) the same holds at every odd prime $p\mid b$
tested ($b=3,5,6,10$), but at $p=2$ there is extra content: the excess of $v_2$ is $0$ for $K\le10$; it is $3,2,3,2,4,3,
4,4,4,4$ for $K=11,\dots,20$ ($b=2$, and the same at $b=6,10$), $23$ at $(b,K,M)=(2,24,19)$ and $50$ at $(2,28,22)$. Away
from $M=\lfloor\lambda K\rfloor$ the excess can appear earlier, for both characters: for $\chi_{-4}$, $b=2$, $K=9$ it
is $4$ at $M=5$ and $3$ at $M=6$. All of this is slack in our favour, since Proposition~\ref{prop:badic} is only a lower
bound. [Numerical]

% ===========================================================================
\section{Cyclotomic denominators}\label{sec:cyclo}
% ===========================================================================

\subsection{Local set-up}
Fix $d\ge1$ and a primitive $d$-th root of unity $\zeta$. Put $\varpi=\tau/\zeta-1$, and let $\ord$ be the order at
$\varpi=0$ (equivalently $v_{\Phi_d}$, since $\Phi_d$ is separable). For $P\in\QQ(\tau)[X]$, $\ord P$ is the minimum
over the $X$-coefficients (the Gauss valuation; it is a valuation), and the \emph{pole order} of $P$ is
$\max(0,-\ord P)$. An element is \emph{regular} if its order is $\ge0$. Since $\tau=\zeta$ makes $r_a=\tau^{-a}$ equal
to $\zeta^{-a}$, two poles $r_a,r_{a'}$ ($a,a'\le M$) coincide at $\zeta$ iff $a\equiv a'\pmod d$. The \emph{clusters}
are $I_\ell=\{a\le M:a\equiv\ell\bmod d\}$, $1\le\ell\le\min(d,M)$, with $m_\ell=|I_\ell|$. With $q'=\lfloor M/d\rfloor$
and $r'=M-q'd$, the $r'$ clusters with $\ell\le r'$ have $q'+1$ elements and the others $q'$.

\begin{lemma}\label{lem:local}
\textup{(a)} $\nu_k$ has a pole at $\zeta$ iff $d\mid k$ and $\chi(k)\ne0$; the pole is simple. This needs $f\nmid d$
for $\chi_{-3}$, and $d$ odd for $\chi_{-4}$. Otherwise $\nu_k$ is regular, and $\nu_k=0$ if $d\mid k$.
\textup{(b)} $R(\tau^n)$ has a pole at $\zeta$ iff $f\mid d$ and $\gcd(n,d)=d/f$, i.e.\ $n=\frac d3(3j\pm1)$ for
$\chi_{-3}$ and $n=\frac d4\cdot(\text{odd})$ for $\chi_{-4}$. The pole is exactly double.
\textup{(c)} Hence $S_a$ is regular if $f\nmid d$, or if $f\mid d$ and $fa<d$. If $f\mid d$ and $fa\ge d$, $S_a$ has
pole order $\le2$.
\textup{(d)} For $a\ne a'$, $\ord(r_a-r_{a'})=1$ if $d\mid a-a'$ and $0$ otherwise.
\end{lemma}
\begin{proof}
(a) $1-\tau^k$ has a simple zero at $\zeta$ iff $d\mid k$ ($\tau^k-1$ is separable). For $\chi_{-3}$: if $3\mid d$ then
$d\mid k$ forces $\chi(k)=0$. For $\chi_{-4}$: if $d$ is even then $d\mid k$ forces $\chi(k)=0$. (b) $\Phi_f(\zeta^n)=0$
iff $\zeta^n$ has order $f$, iff $d/\gcd(d,n)=f$. The zero of $\Phi_f(\tau^n)$ is simple, since $\Phi_f(\tau^n)$
divides the separable polynomial $\tau^{fn}-1$, and the numerator $\zeta^n(1-\zeta^{2n})$ is nonzero, as $\zeta^n$ has
order $f>2$. (c) The least polar $n$ is $d/f$. (d) For $c\ne0$, $\tau^c-1=\pm\tau^{\min(c,0)}\prod_{e\mid|c|}\Phi_e(\tau)$
is squarefree, so $v_{\Phi_d}(1-\tau^c)=1$ if $d\mid c$ and $0$ otherwise; and $r_a-r_{a'}=\tau^{-a}(1-\tau^{a-a'})$.
\end{proof}

So the orders $d$ fall into the following cases.
\begin{itemize}
\item \emph{Case A}, $f\mid d$: tails polar for $fa\ge d$, moments regular (both characters).
\item \emph{Case B}, $f\nmid d$ for $\chi_{-3}$, $d$ odd for $\chi_{-4}$: moments polar (simple), tails regular.
\item \emph{Case C}, $d\equiv2\bmod4$ (only $\chi_{-4}$): every piece is regular.
\end{itemize}

\subsection{The bounds}
Put $c(m)=\sum_{j=0}^{m-1}\max(0,m+1-2j)$, so that $c(0)=0$ and $c(m)=\lfloor(m+2)^2/4\rfloor$ for $m\ge1$, and
$c_B(m)=\sum_{j<m}\max(0,m-2-2j)=\lfloor(m-1)^2/4\rfloor$ ($m\ge1$). Let $\rho_d=(2K-M-d-1)_+$.

\begin{definition}\label{def:E}
\textup{(A)} If $f\mid d$: for $1\le\ell\le\min(d,M)$ and $0\le j<m_\ell$ let $\gamma_{\ell,j}=\max(0,m_\ell+1-2j)$, except
$\gamma_{\ell,m_\ell-1}=0$ when $f\ell<d$. Put $\Eb(d)=W_A(d)=\sum_\ell\sum_j\gamma_{\ell,j}$.
\textup{(B$_3$)} For $\chi_{-3}$ and $3\nmid d$: $\Eb(d)=W_B(d)+\rho_d$, with $W_B(d)=\sum_\ell c_B(m_\ell)$.
\textup{(B$_4$)} For $\chi_{-4}$ and $d$ odd: $\Eb(d)=\min\bigl(K,(M-2d)_++\rho_d\bigr)$.
\textup{(C)} For $\chi_{-4}$ and $d\equiv2\bmod4$: $\Eb(d)=0$.
\end{definition}

The exception in (A) changes only clusters with $m_\ell\le2$, since $\max(0,m+1-2(m-1))=\max(0,3-m)$; it lowers the
weight by $2$ for a singleton and by $1$ for a pair. If $d\ge M$ every cluster is a singleton and
\begin{equation}\label{eq:A1}
W_A(d)=2\,\#\{a\le M:fa\ge d\}=2\Bigl(M-\frac df+1\Bigr)_+\qquad(f\mid d,\ d\ge M),
\end{equation}
which vanishes for $d\ge fM+f$. For $f\mid d\le M$, write $d=ft$. The exception clusters are $\ell\le t-1$ and the
large clusters are $\ell\le r'$, so
\begin{multline}\label{eq:WAclosed}
W_A(d)=r'c(q'+1)+(d-r')c(q')\\-\min(t-1,r')\max(0,2-q')-\max(0,t-1-r')\max(0,3-q')\qquad(q'\ge1).
\end{multline}
(For $q'=0$ we use \eqref{eq:A1}; with $c(0)=0$ this is consistent, but \eqref{eq:WAclosed} is only claimed for
$q'\ge1$.)

\begin{proposition}\label{prop:local}
For every $d\ge1$ the pole order of $\Delta_{K,\tau}(X)$ at $\zeta$ is at most $\Eb(d)$.
\end{proposition}

The proof occupies the rest of this section: case A in \S\ref{ssec:A}, case B$_3$ in \S\ref{ssec:B3}, case B$_4$ in
\S\ref{ssec:B4} and case C in \S\ref{ssec:C}.

\subsection{The cluster-adapted basis}\label{ssec:basis}
Suppose $d\le M-1$, so all $d$ clusters are nonempty. For $I_\ell=\{a_1<\dots<a_m\}$ write $r_i=r_{a_i}$,
$F_\ell=\prod_i(s-r_i)$, $G_\ell=F/F_\ell$, and
\[
N_{\ell,j}=G_\ell\prod_{i=m-j+1}^m(s-r_i)\quad(0\le j<m),\qquad s^iF\quad(0\le i<K-M).
\]
These are $K$ monic polynomials in $\ZZ[\tau^{-1}][s]$ (there are exactly $K$ of them because $M\le K$), of degrees
$M-m+j<M$ and $M+i$; call them the \emph{adapted basis}.

\begin{lemma}\label{lem:basis}
The transition matrix $U$ from $1,s,\dots,s^{K-1}$ to the adapted basis has $\det U$ a $\Phi_d$-adic unit. Hence
$\ord\det[L_X(\varphi\psi/F)]_{\varphi,\psi}=\ord\Delta_{K,\tau}(X)$, the determinant being over the adapted basis.
\end{lemma}
\begin{proof}
$\det U\in\ZZ[\tau^{\pm1}]$. Reduce modulo $\Phi_d$ (residue field $\QQ(\zeta)$). The node $r_a$, $a\in I_\ell$, goes
to $\rho_\ell=\zeta^{-\ell}$, and $\rho_1,\dots,\rho_d$ are distinct. The reductions are
$\bar N_{\ell,j}=\bar G_\ell(s)(s-\rho_\ell)^j$ with $\bar G_\ell=\prod_{\ell'\ne\ell}(s-\rho_{\ell'})^{m_{\ell'}}$, and
$s^i\bar F$ with $\bar F=\prod_\ell(s-\rho_\ell)^{m_\ell}$. In a linear relation the $\bar F$-part has degree $\ge M$
unless it is $0$, and the $\bar N$-part has degree $\le M-1$; so the $\bar F$-part vanishes. Reducing modulo
$(s-\rho_\ell)^{m_\ell}$ kills $\bar N_{\ell',j}$ for $\ell'\ne\ell$ and leaves
$\bar G_\ell\sum_jc_{\ell,j}(s-\rho_\ell)^j\equiv0$, with $\bar G_\ell$ a unit modulo $(s-\rho_\ell)^{m_\ell}$; so all
$c_{\ell,j}=0$. Thus $\det U\not\equiv0\bmod\Phi_d$. For the second statement: the determinant over the adapted basis
is $(\det U)^2(\pm\kappa)^{-K}\Delta_{K,\tau}(X)$, and $(\det U)^2(\pm\kappa)^{-K}$ is a unit not involving $X$.
\end{proof}

\begin{lemma}\label{lem:entries}
Let $\varphi,\psi$ be in the adapted basis and put $c_a=L_X(1/(s-r_a))=-(X-S_a)/r_a$.
\textup{(i)} If $\varphi,\psi$ belong to different clusters, or one of them is some $s^iF$, then $F\mid\varphi\psi$ and
the entry is $L(Q)$ with $Q=\varphi\psi/F\in\ZZ[\tau^{\pm1}][s]$.
\textup{(ii)} If $\varphi=N_{\ell,j}$, $\psi=N_{\ell,k}$, $J=\max(j,k)$, then
\[
\frac{\varphi\psi}F=Q+\sum_{i\le m-J}\frac{R_{a_i}}{s-r_i},\qquad L_X\Bigl(\frac{\varphi\psi}F\Bigr)=L(Q)+\sum_{i\le
m-J}R_{a_i}c_{a_i},
\]
with $Q\in\ZZ[\tau^{\pm1}][s]$, $\ord R_{a_i}\ge j+k-(m-1)$, and $\sum_iR_{a_i}$ regular.
\end{lemma}
\begin{proof}
(i) $F/F_\ell$ and $F/F_{\ell'}$ together contain every factor of $F$. (ii) With $J'=\min(j,k)$,
$\varphi\psi/F=G_\ell\prod_{u>m-J'}(s-r_u)/\prod_{u\le m-J}(s-r_u)$, and division by a monic polynomial gives $Q$. The
residue at $r_i$, $i\le m-J$, is $R_{a_i}=G_\ell(r_i)\prod_{u>m-J'}(r_i-r_u)/\prod_{u\le m-J,u\ne i}(r_i-r_u)$. By
Lemma~\ref{lem:local}(d), $G_\ell(r_i)$ is a unit, the numerator has order $J'$ and the denominator order $m-J-1$. The
sum of all residues is a coefficient of the expansion at infinity of a quotient of monic polynomials, hence regular.
\end{proof}

\subsection{\texorpdfstring{Case A: $f\mid d$}{Case A: f | d}}\label{ssec:A}
By Lemma~\ref{lem:local}(a) every moment is regular (indeed $\nu_k=0$ when $d\mid k$), so $L$ of a polynomial with
regular coefficients is regular. By (b) and (c), $c_a$ is regular for $fa<d$ and has pole order $\le2$ for $fa\ge d$.
The symmetry \eqref{eq:sym} is not used in case A: the inputs are (P1) the moments are regular at $f\mid d$, and (P2) the
tail poles are double and located at $\gcd(n,d)=d/f$.

\begin{proof}[Proof of Proposition~\ref{prop:local} in case A]
\emph{A1: $d\ge M$.} No two poles coincide, so $1/F'(r_a)$ is a unit. In the monomial basis
$L_X(s^{i+j}/F)=P_{ij}-\sum_ac_ar_a^{i+j-1}/F'(r_a)$ with $P$ regular, i.e.\ the matrix is $P+\sum_ac_a\beta_au_au_a^{\mathsf T}$
with units $\beta_a$. The determinant is affine in each $c_a$, so the pole order is at most
$2\#\{a\le M:fa\ge d\}$, which is \eqref{eq:A1}.

\emph{A2: $d\le M-1$.} Use the adapted basis. Entries as in Lemma~\ref{lem:entries}(i) are regular. A same-cluster
entry is $L(Q)$ plus $\sum_iR_{a_i}c_{a_i}$, each term of order $\ge j+k-(m-1)-2$, so its pole order is at most
$\max(0,m+1-j-k)\le\frac12\gamma_{\ell,j}+\frac12\gamma_{\ell,k}$ (without exceptions). If $J=m-1$, the only surviving
node is $a_1=\ell$; if $f\ell<d$, then $c_\ell$ is regular and $\ord R_{a_1}\ge J'\ge0$, so the whole entry is regular.
Setting $\gamma_{\ell,m-1}=0$ affects only entries with $\max(j,k)=m-1$, all regular in that case. So every entry
$e_{uv}$ satisfies $\ord e_{uv}\ge-(\gamma_u+\gamma_v)/2$, every term of the Leibniz expansion has order
$\ge-\sum_u\gamma_u=-W_A(d)$, and Lemma~\ref{lem:basis} concludes.
\end{proof}

For $\chi_{-3}$ this is literally the case-A bound of \cite{KriX3}, there applied at $3\nmid d$; nothing in its proof
uses the class of $d$ beyond (P1) and (P2). For $J\le m-2$ the node $a_2=\ell+d$ survives and $fa_2>d$, so the argument
gives no further exceptions.

\subsection{\texorpdfstring{Case B for $\chi_{-3}$: $3\nmid d$}{Case B for chi(-3): 3 does not divide d}}\label{ssec:B3}
Every tail is regular (Lemma~\ref{lem:local}(c)), so every $c_a$ is regular, and $\nu_k$ has a simple pole iff $d\mid k$
and $3\nmid k$.

\begin{lemma}[periodicity]\label{lem:period}
Let $\chi=\chi_{-3}$ and $3\nmid d$. If $a\equiv a'\pmod d$, then $\ord(c_{a'}-c_a)\ge1$.
\end{lemma}
\begin{proof}
Say $a'=a+td$. Then $S_{a'}-S_a=\sum_{a<n\le a'}R(\tau^n)$ is regular, and its value at $\zeta$ is $t$ times the period
sum $\sum_{n\bmod d}R(\zeta^n)$. The pairing $n\leftrightarrow-n$ on $\ZZ/d\ZZ$ sends $\zeta^n$ to $\zeta^{-n}$ and
$R(\zeta^n)$ to $-R(\zeta^n)$, by \eqref{eq:sym}. Its fixed points are $n=0$, where $R(1)=0$, and, for even $d$,
$n=d/2$, where $\zeta^{d/2}=-1$ and $R(-1)=0$. So the period sum vanishes. Also $\tau^{a'}\equiv\tau^a\pmod\varpi$.
Hence $c_{a'}-c_a=-X(\tau^{a'}-\tau^a)+\tau^{a'}(S_{a'}-S_a)+(\tau^{a'}-\tau^a)S_a\equiv0$.
\end{proof}

In \cite{KriX3} the same vanishing comes from $g(1/y)=g(y)$ together with $\chi(-n)=-\chi(n)$; here the sign sits in $R$.

\begin{proof}[Proof of Proposition~\ref{prop:local} in case B$_3$]
If $d\ge M$ use the monomial basis: all $c_a$ and all $1/F'(r_a)$ are regular, so only the polynomial parts below
contribute, and the bound is $\rho_d$. Let $d\le M-1$ and use the adapted basis.

\emph{Proper parts.} For a same-cluster pair write
$\sum_iR_{a_i}c_{a_i}=c_{a_1}\sum_iR_{a_i}+\sum_iR_{a_i}(c_{a_i}-c_{a_1})$. The first term is regular by
Lemma~\ref{lem:entries}(ii), the second has order $\ge j+k-(m-1)+1$ by Lemma~\ref{lem:period}. So this \emph{proper
part} has pole order at most $\max(0,m-2-j-k)$. Give $N_{\ell,j}$ the weight $H_{\ell,j}=\frac12\gamma''_{\ell,j}$ with
$\gamma''_{\ell,j}=\max(0,m_\ell-2-2j)$, and $s^iF$ the weight $0$; then $\sum_\varphi2H_\varphi=W_B(d)$. Multiply row
$\varphi$ by $\varpi^{\lceil H_\varphi\rceil}$ and column $\psi$ by $\varpi^{\lfloor H_\psi\rfloor}$. For a
same-cluster pair, if both weights are positive then $H_j$ and $H_k$ have equal fractional parts, so
$\lceil H_j\rceil+\lfloor H_k\rfloor=H_j+H_k=m-2-j-k$; if $H_k=0$, then $2k\ge m-2$ and
$\lceil H_j\rceil\ge H_j\ge m-2-j-k$; if $H_j=0<H_k$, then $2j\ge m-2$ gives $m-2-j-k\le H_k$, and since $m-2-j-k$ is an
integer, $\lfloor H_k\rfloor\ge m-2-j-k$. So the scaled proper parts are regular.

\emph{Polynomial parts.} Let $P_d=\{k\le2K-2-M:d\mid k,\ 3\nmid k\}$ and write $\nu_k=u_k\varpi^{-1}$ with $u_k$ regular
for $k\in P_d$. For basis elements $\varphi,\psi$ let $(\varphi\psi/F)_+$ be the polynomial part; the polar part of
$L((\varphi\psi/F)_+)$ is $\varpi^{-1}\cB(\varphi,\psi)$ with
\[
\cB(\varphi,\psi)=\sum_{k\in P_d}u_k\,[s^k]\Bigl(\frac{\varphi\psi}F\Bigr)_{\!+},
\]
a symmetric bilinear form on polynomials of degree $<K$, not involving $X$. If $\deg\varphi\le d+M-K$, then
$\deg(\varphi\psi/F)_+\le d-1<\min P_d$, so $\cB(\varphi,\cdot)=0$ identically (over the local ring, before any
reduction). These $\varphi$ form a free submodule of rank $\min(K,(d+M-K+1)_+)$, so $\rk\cB\le\rho_d$ over the fraction
field, in every basis of the polynomials of degree $<K$ (the rank does not change under the unimodular change of basis
of Lemma~\ref{lem:basis}, nor under the diagonal scaling).

\emph{The determinant.} After scaling, the matrix is $A+\varpi^{-1}B$, where $A$ has regular entries in
$\QQ(\tau)_{(\varpi)}[X]$ (the regular parts of the polynomial parts and the scaled proper parts) and $B$ is the scaled
matrix of $\cB$, of rank $\le\rho_d$. By multilinearity in the columns, $\det(A+\varpi^{-1}B)=\sum_S\varpi^{-|S|}\det(A|_SB)$,
over the sets $S$ of columns taken from $B$; a term with $|S|>\rho_d$ vanishes. So the scaled determinant has pole order
$\le\rho_d$, and undoing the scaling costs $\sum_\varphi(\lceil H_\varphi\rceil+\lfloor H_\varphi\rfloor)=W_B(d)$. With
Lemma~\ref{lem:basis} the pole order of $\Delta_{K,\tau}$ is at most $W_B(d)+\rho_d$.
\end{proof}

\begin{remark}\label{rem:smith}
Equivalently, the last step is a Smith-form argument in the Gauss-valuation discrete valuation ring of $\QQ(\tau)(X)$,
whose valuation is the Gauss order: since the scaled $\cB$ has no $X$, the row and column operations that bring it to
$\mathrm{diag}(I_{\rho'},0)$ modulo $\varpi$ ($\rho'\le\rho_d$) can be taken over $\QQ(\tau)_{(\varpi)}$; afterwards $K-\rho'$
columns of $\varpi A+B$ lie in $\varpi\,\QQ(\tau)_{(\varpi)}[X]$, and the determinant of $\varpi A+B$ has Gauss order
$\ge K-\rho'$.
\end{remark}

\subsection{\texorpdfstring{Tools for $\chi_{-4}$}{Tools for chi(-4)}: the fixed-centre basis and two-variable interpolation}\label{ssec:tools}
In this and the next two subsections $\chi=\chi_{-4}$ and $4\nmid d$. Write $\tau=\zeta e^t$; then $t=\log(1+\varpi)$ is a
uniformiser at $\zeta$, and we compute in $\QQ(\zeta)[[t]]$, with $\ord$ the $t$-adic order. The nodes are
$r_a=\zeta^{-a}e^{-at}=\rho_\ell e^{-at}$ for $a\in I_\ell$, with centres $\rho_\ell=\zeta^{-\ell}$, pairwise distinct.

\emph{The fixed-centre basis.} It consists of
\begin{gather*}
G_{\ell,j}=\frac F{F_\ell}\,(s-\rho_\ell)^j\quad(1\le\ell\le\min(d,M),\ 0\le j<m_\ell),\\
s^iF\quad(0\le i<K-M).
\end{gather*}
These are $K$ polynomials with regular coefficients, of degrees $M-m_\ell+j<M$ and $M+i$. Modulo $t$, $\bar F=\prod_\ell
(s-\rho_\ell)^{m_\ell}$ and $\bar G_{\ell,j}=\prod_{\ell'\ne\ell}(s-\rho_{\ell'})^{m_{\ell'}}(s-\rho_\ell)^j$, and the
argument of Lemma~\ref{lem:basis} shows that the $\bar G_{\ell,j}$ are $M$ independent polynomials of degree $<M$. So the
change of basis from $1,\dots,s^{K-1}$ has unit determinant (block triangular, the $s^iF$ being monic of degree $M+i$),
and the order of the determinant over this basis equals $\ord\Delta_{K,\tau}(X)$.

\emph{Entries.} Cross-cluster and $s^iF$ entries are $L$ of polynomials with regular coefficients, since $F$ divides
the product. For a same-cluster pair $(\ell,j),(\ell,k)$ put $x_i=r_{a_i}$. Then
$G_{\ell,j}G_{\ell,k}/F=(F/F_\ell)(s-\rho_\ell)^{j+k}/F_\ell=Q_{jk}+\sum_iR_i/(s-x_i)$, with $Q_{jk}$ regular ($F_\ell$ is
monic) and $R_i=(F/F_\ell)(x_i)(x_i-\rho_\ell)^{j+k}/F_\ell'(x_i)$. Since $F_\ell'(x_i)=\prod_{u\ne i}(x_i-x_u)$,
\begin{equation}\label{eq:entryDD}
\text{entry}((\ell,j),(\ell,k))=L(Q_{jk})-\cD_\ell\bigl[U_\ell(x)(x-\rho_\ell)^{j+k}(X-S(x))\bigr],
\end{equation}
for any function $S$ with $S(x_i)=S_{a_i}$, where $\cD_\ell[\phi]=\sum_i\phi(x_i)/\prod_{u\ne i}(x_i-x_u)$ is the divided
difference at the nodes of $I_\ell$ and $U_\ell(x)=(F/F_\ell)(x)/x$. $U_\ell$ is a unit in $\QQ(\zeta)[[t,x-\rho_\ell]]$:
its value at $(0,\rho_\ell)$ is $\prod_{\ell'\ne\ell}(\rho_\ell-\rho_{\ell'})^{m_{\ell'}}/\rho_\ell\ne0$.

\begin{lemma}[divided differences of two-variable series]\label{lem:DD}
Let $A$ be a $\QQ(\zeta)$-algebra, $\phi\in A[[t,x-\rho]]$, and let $x_1,\dots,x_m\in\QQ(\zeta)[[t]]$ be distinct with
$x_i-\rho\in t\QQ(\zeta)[[t]]$ and $\ord(x_i-x_u)=1$ for $i\ne u$. Then $\phi[x_1,\dots,x_m]=\sum_i\phi(x_i)/\prod_{u\ne
i}(x_i-x_u)$ lies in $A[[t]]$, and its constant term is the coefficient of $t^0(x-\rho)^{m-1}$ in $\phi$.
\end{lemma}
\begin{proof}
Write $\phi=\sum\phi_{\alpha,n}t^\alpha(x-\rho)^n$. The divided difference of $(x-\rho)^n$ is
$h_{n-m+1}(x_1-\rho,\dots,x_m-\rho)$, which is $0$ for $n<m-1$ and has order $\ge n-m+1$; so the term $(\alpha,n)$
contributes order $\ge\alpha+n-m+1\ge0$. Each weight $1/\prod_{u\ne i}(x_i-x_u)$ has order exactly $-(m-1)$ (for the nodes
of a cluster this is Lemma~\ref{lem:local}(d)), so $\phi\mapsto\phi[x_1,\dots,x_m]$ is a fixed $\QQ(\zeta)((t))$-linear
combination of $t$-adically continuous evaluations, and the series converges $t$-adically. Order $0$ arises only from
$(\alpha,n)=(0,m-1)$, where $h_0=1$.
\end{proof}

\begin{lemma}[tails on a cluster]\label{lem:interp}
Let $4\nmid d$, put $G_d(y)=\sum_{n\bmod d}R(\zeta^ny)=d\sum_{d\mid k}\chi(k)k\,y^k$ \textup{(}as rational functions\textup{)},
and fix a class $\ell$. Then:
\begin{itemize}
\item there is $\Psi_\ell\in\QQ(\zeta)[[t,x-\rho_\ell]]$ with $\Psi_\ell(r_a,t)=t\,S_a$ for every $a\in I_\ell$;
\item $\Psi_\ell(x,0)=\frac1d\int_0^{\log(\rho_\ell/x)}G_d(e^v)\,dv$;
\item if $G_d\equiv0$, then $\Psi_\ell=t\,\Psi^0_\ell$ with $\Psi^0_\ell\in\QQ(\zeta)[[t,x-\rho_\ell]]$.
\end{itemize}
\end{lemma}
\begin{proof}
\emph{Taylor coefficients.} Every $R(\tau^n)=R(\zeta^ne^{nt})$ is analytic at $t=0$ (Lemma~\ref{lem:local}(b)), and
$\frac d{dt}R(\zeta^ne^{nt})=n(\theta R)(\zeta^ne^{nt})$. So $[t^r]S_a=P_r(a):=\sum_{n\le a}\frac{n^r}{r!}c_r(n)$ with
$c_r(n)=(\theta^rR)(\zeta^n)$, which is $d$-periodic in $n$.

\emph{Polynomiality.} Split the sum by residues modulo $d$ and apply Faulhaber's formula to each progression. For $a$ in
one class $a\equiv\ell\bmod d$ ($a\ge1$), $P_r(a)=\sum_{s\le r+1}p^{(\ell)}_{r,s}a^s$ is a polynomial of degree $\le r+1$;
this holds down to $a=\ell$, since Faulhaber's antidifference gives $0$ for an empty sum. Its $a^{r+1}$ coefficient is
$p_{r,r+1}=\frac1{r!\,d\,(r+1)}\sum_{n\bmod d}c_r(n)=(\theta^rG_d)(1)/(d\,(r+1)!)$, independent of $\ell$; here
$G_d$ is regular at $y=1$.

\emph{Substitution.} On $I_\ell$, $x=r_a=\rho_\ell e^{-at}$, so $a=-\Lambda/t$ with $\Lambda=\log(x/\rho_\ell)\in(x-\rho_\ell)
\QQ(\zeta)[[x-\rho_\ell]]$. Put
\[
\Psi_\ell=\sum_r\sum_{s\le r+1}p^{(\ell)}_{r,s}(-1)^st^{r+1-s}\Lambda^s.
\]
Each term has total degree $\ge r+1$ in $(t,x-\rho_\ell)$, so $\Psi_\ell\in\QQ(\zeta)[[t,x-\rho_\ell]]$. At $x=r_a$,
$\Lambda=-at$; this substitution is legitimate since $r_a-\rho_\ell\in t\QQ(\zeta)[[t]]$, and it gives
$\sum_rt^{r+1}P_r(a)=tS_a$.

\emph{The value at $t=0$.} Only $s=r+1$ survives:
\[
\Psi_\ell(x,0)=\frac1d\sum_r(\theta^rG_d)(1)\frac{(-\Lambda)^{r+1}}{(r+1)!}=\frac1d\int_0^{-\Lambda}G_d(e^v)\,dv,
\]
since $G_d(e^v)=\sum_r(\theta^rG_d)(1)v^r/r!$.

\emph{$G_d\equiv0$.} Then $p_{r,r+1}=0$, every term has $t$-degree $\ge1$, and $\Psi^0_\ell=\Psi_\ell/t$ has total degree
$\ge r$ in its $r$-th part. Finally, for $|y|<1$, $\sum_nR(\zeta^ny)=\sum_k\chi(k)ky^k\sum_n\zeta^{nk}=d\sum_{d\mid k}
\chi(k)ky^k$.
\end{proof}

\begin{remark}[formal bookkeeping]\label{rem:summable}
The convergence of $\Psi_\ell$, the substitution $x=r_a$ and its interchange with $\cD_\ell$ all follow from one
summability statement. Let $\mathcal A=\QQ(\zeta)[X][[t,y]]$, $y=x-\rho$. A family $(\phi_i)$ in $\mathcal A$ whose
total $(t,y)$-degree tends to $\infty$ is summable. For $y_0\in t\,\QQ(\zeta)[[t]]$ the evaluation $y\mapsto y_0$ is a
ring homomorphism $\mathcal A\to\QQ(\zeta)[X][[t]]$ that does not lower the $t$-order below the total degree, so
$\mathrm{ev}(\sum\phi_i)=\sum\mathrm{ev}(\phi_i)$, a summable family. In $\Psi_\ell$ the term
$p_{r,s}(-1)^st^{r+1-s}\Lambda^s$ has total degree $\ge r+1$ ($\Lambda\in y\,\QQ(\zeta)[[y]]$), and at
$y_0=\rho_\ell(e^{-at}-1)$ we have $\Lambda(y_0)=-at$ as formal series; so $\Psi_\ell(r_a)=\sum_rt^{r+1}P_r(a)$, the
Taylor series of the analytic function $tS_a$. The divided difference $\cD_\ell$ is a fixed $\QQ(\zeta)((t))$-combination
of $m$ evaluations with weights of order $-(m-1)$, so it commutes with summable sums. A finite version avoids limits
altogether: every entry of the $K\times K$ matrix in case B has pole order $\le1$, so $\det$ has $t$-order $\ge-K$ and its
coefficients through $t^N$ depend only on the entries modulo $t^{N+K}$; truncating $\Psi_\ell$ at total degree $K+N+m$
turns every identity above into an identity of polynomials.
\end{remark}

\begin{corollary}[the residue interpolant]\label{cor:dz}
\textup{(i)} If $d$ is odd, then $G_d(y)=d^2\chi(d)R(y^d)$ and
\begin{gather*}
\Psi_\ell(x,0)=\chi(d)\bigl(R_0(x^d)-\tfrac12\bigr)=-\chi(d)\,\frac{(1-x^d)^2}{2(1+x^{2d})}=(x-\rho_\ell)^2V_\ell(x),\\
V_\ell(\rho_\ell)=-\frac{\chi(d)d^2}{4\rho_\ell^2}\ne0 .
\end{gather*}
So $\Psi_\ell(x,0)$ has a double zero at every centre.
\textup{(ii)} If $d\equiv2\bmod4$, then $G_d\equiv0$.
\end{corollary}
\begin{proof}
(i) $\chi$ is completely multiplicative, so $G_d(y)=d\sum_j\chi(dj)dj\,y^{dj}=d^2\chi(d)R(y^d)$. Since
$\frac d{dv}R_0(e^{dv})=d\,R(e^{dv})$ and $(\rho_\ell/x)^d=x^{-d}$ ($\rho_\ell^d=1$),
$\Psi_\ell(x,0)=\chi(d)(R_0(x^{-d})-R_0(1))=\chi(d)(R_0(x^d)-\frac12)$, using $R_0(1/y)=R_0(y)$. Now
$R_0(y)-\frac12=-(1-y)^2/(2(1+y^2))$, $1+\rho_\ell^{2d}=2$, and $x^d-1$ has a simple zero at $\rho_\ell$ with derivative
$d\rho_\ell^{d-1}$. (ii) $d\mid k$ forces $k$ even, so $\chi(k)=0$.
\end{proof}

\subsection{\texorpdfstring{Case B for $\chi_{-4}$: $d$ odd}{Case B for chi(-4): d odd}}\label{ssec:B4}
This is the analogue of the argument of \cite{UPLC} at orders divisible by four (there for the co-divisor twist); it is a
paper argument in \cite{UPLC}, not part of its Lean proof.

\begin{proof}[Proof of Proposition~\ref{prop:local} in case B$_4$]
Use the fixed-centre basis.

\emph{(B1) Simple poles.} The polynomial parts $L(Q)$ involve the $\nu_k$, which have at most simple poles
(Lemma~\ref{lem:local}(a)). For the cluster parts take $S(x)=\Psi_\ell(x,t)/t$ in \eqref{eq:entryDD}
(Lemma~\ref{lem:interp}); then the cluster part is $-t^{-1}\cD_\ell[\phi_{jk}]$ with
$\phi_{jk}=U_\ell(x)(x-\rho_\ell)^{j+k}\bigl(tX-\Psi_\ell(x,t)\bigr)\in\QQ(\zeta)[X][[t,x-\rho_\ell]]$, and
$\cD_\ell[\phi_{jk}]\in\QQ(\zeta)[X][[t]]$ by Lemma~\ref{lem:DD}. So the matrix is $t^{-1}B$ with $B$ regular.

\emph{(B2) Cluster residues: rank $\le(m_\ell-2)_+$ per cluster.} By Lemma~\ref{lem:DD} the residue of the cluster part
of entry $((\ell,j),(\ell,k))$ is $-[(x-\rho_\ell)^{m-1}]\phi_{jk}(x,0)$. The term $tX$ vanishes at $t=0$, so the residue
does not involve $X$. By Corollary~\ref{cor:dz}(i), $\phi_{jk}(x,0)=-U_\ell(x)|_{t=0}V_\ell(x)(x-\rho_\ell)^{j+k+2}$, a
unit times $(x-\rho_\ell)^{j+k+2}$. So the residue vanishes unless $j+k+2\le m-1$; the rows $j\ge m-2$ of the cluster
residue block are zero, and its rank is $\le(m_\ell-2)_+$. For balanced sizes $\sum_\ell(m_\ell-2)_+=(M-2d)_+$: for
$q'\ge2$ the sum is $\sum_\ell(m_\ell-2)=M-2d$, and for $q'\le1$ every term is $0$ and $M<2d$.

\emph{(B3) Polynomial-part residues: rank $\le\rho_d$.} The residue of $L((\varphi\psi/F)_+)$ is
$\cB(\varphi,\psi)=\sum_{k\in P_d}\Res(\nu_k)[s^k](\bar\varphi\bar\psi/\bar F)_+$, with $P_d=\{k\le2K-2-M:d\mid k,\ k\text{
odd}\}$ (reduction modulo $t$ commutes with division by the monic $F$). If $\deg\bar\varphi\le d+M-K$ then
$\deg(\bar\varphi\bar\psi/\bar F)_+\le d-1<\min P_d$, so these $\bar\varphi$, a space of dimension $d+M-K+1$ (when this is
$\ge0$), lie in the radical of $\cB$ on the polynomials of degree $<K$ over $\QQ(\zeta)$. The fixed-centre basis reduces
to a basis of that space, so the polynomial residue matrix has rank $\le\rho_d$ (and $0$ if $P_d=\emptyset$).

\emph{(B4) The rank lemma.} The residue matrix $B\bmod t$, the sum of the matrix of $\cB$ and the cluster blocks, has
entries in $\QQ(\zeta)$ (no $X$) and rank $R\le\rho_d+(M-2d)_+$. Choose $P,Q\in\mathrm{GL}_K(\QQ(\zeta))$ with
$P(B\bmod t)Q=\mathrm{diag}(I_{R'},0)$, $R'\le R$. The last $K-R'$ rows of $PBQ$ are divisible by $t$, so
$\det B\in t^{K-R'}\QQ(\zeta)[X][[t]]$, and $\det(t^{-1}B)$ has pole order $\le R'\le\min(K,(M-2d)_++\rho_d)$,
coefficientwise in $X$. The unit change of basis concludes.
\end{proof}

The symmetry enters only through $R_0(1/y)=R_0(y)$ in Corollary~\ref{cor:dz}. (B2) uses only the order of vanishing of
$\Psi_\ell(x,0)$ at $\rho_\ell$; the class-dependent coefficients $p^{(\ell)}_{r,s}$ with $s\le r$ enter only the regular
part.

\begin{remark}[what the case-B$_4$ bound buys]\label{rem:buys}
For $M\le K$ and every odd $d$,
\begin{equation}\label{eq:buys}
\min\bigl(K,(M-2d)_++\rho_d\bigr)=\min\bigl(K,W_B(d)+\rho_d\bigr).
\end{equation}
Indeed $(m-2)_+=c_B(m)$ for $m\le4$ and $(m-2)_+<c_B(m)$ for $m\ge5$, so $(M-2d)_+=\sum_\ell(m_\ell-2)_+\le W_B(d)$, with
equality unless some cluster has $m_\ell\ge5$, which needs $M>4d$. Suppose $M>4d$. If $\rho_d>0$, then
$(M-2d)+\rho_d=2K-3d-1\ge K$, since $K\ge M>4d$, so both sides of \eqref{eq:buys} equal $K$. If $\rho_d=0$, then
$d\ge2K-M-1\ge M-1\ge4d$, which is impossible. So for the parameters used here the double zero (B2) reproduces exactly
the cluster cost $W_B(d)$ of case B$_3$. That cost could also be obtained without (B2): Lemma~\ref{lem:period} and the
proof of case B$_3$ apply verbatim to $\chi_{-4}$ at odd $d$ (the tails are regular, the moments have simple poles
exactly at $d\mid k$, $k$ odd, and the pairing $n\leftrightarrow-n$ has the single fixed point $n=0$), and give
$W_B(d)+\rho_d$. What is new at odd $d$ is the cap $\Eb(d)\le K$, which comes from (B1), ``every entry has at most a
simple pole'', and uses no symmetry. The symmetry is still needed for the cluster cost: without it $\Psi_\ell(x,0)$ has in
general only a simple zero at $\rho_\ell$, the argument gives only $\min(K,(M-d)_++\rho_d)$, and the control of
Remark~\ref{rem:controls}(3) shows that the stronger bound then fails. The double-zero argument gives the cluster term
$(M-2d)_+$ also for $M>K$, where it can be smaller than $W_B(d)$; we do not need this.
\end{remark}

\subsection{\texorpdfstring{Case C for $\chi_{-4}$: $d\equiv2\bmod4$}{Case C for chi(-4): d = 2 mod 4}}\label{ssec:C}
\begin{proposition}\label{prop:caseC}
If $d\equiv2\bmod4$, then $\Delta_{K,\tau}(X)$ is regular at $\zeta$.
\end{proposition}
\begin{proof}
No piece is polar. The tails are regular: $\zeta^n$ never has order $4$, since $4\nmid d$. The moments are regular: if
$d\mid k$ then $k$ is even and $\nu_k=0$. So the polynomial parts are regular in the fixed-centre basis. For the cluster
parts, $G_d\equiv0$ by Corollary~\ref{cor:dz}(ii), so by Lemma~\ref{lem:interp} $S_a=\Psi^0_\ell(r_a,t)$ with $\Psi^0_\ell\in
\QQ(\zeta)[[t,x-\rho_\ell]]$, and the cluster part $-\cD_\ell[U_\ell(x-\rho_\ell)^{j+k}(X-\Psi^0_\ell)]$ is regular by
Lemma~\ref{lem:DD}. All entries are regular and the change of basis is a unit.
\end{proof}

A shorter route needs neither the fixed-centre basis nor a rank argument: \emph{every entry in the monomial basis is
regular at $\zeta$.} Indeed, $G_d\equiv0$ uses only that $\chi_{-4}$ vanishes on even integers (every multiple of $d$ is
even), not the symmetry $y\mapsto1/y$. With $F=\prod_\ell F_\ell$ and $F'(r_a)=(F/F_\ell)(r_a)F'_\ell(r_a)$ for
$a\in I_\ell$,
\[
L_X\Bigl(\frac{s^n}F\Bigr)=L(Q_n)-\sum_\ell\cD_\ell\Bigl[\frac{x^{n-1}}{(F/F_\ell)(x)}\bigl(X-\Psi^0_\ell(x,t)\bigr)\Bigr],
\]
where $Q_n$ is the polynomial part (regular, as the moments are) and $1/(F/F_\ell)$ is a unit in
$\QQ(\zeta)[[t,x-\rho_\ell]]$. Each divided difference is regular by Lemma~\ref{lem:DD}, so every entry of
$[L_X(s^{i+j}/F)]$ is regular, and so is its determinant.

With the bounds of \cite{KriX3} one would charge $W_B(d)$ here; the analogous order class in \cite{UPLC} is charged
$\lfloor m^2/4\rfloor$ per cluster there, assuming no cancellation. A control for this step is in
Remark~\ref{rem:controls}(5).

\subsection{The global denominator}
\begin{corollary}\label{cor:global}
Let $C_K(\tau)=\prod_{d\ge1}\Phi_d(\tau)^{\Eb(d)}$, a finite product. Then $C_K(\tau)\Delta_{K,\tau}(X)\in
\ZZ[\tau,\tau^{-1}][X]$.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:ring} a coefficient is $N/(\tau^e\prod_d\Phi_d^{a_d})$ with $N\in\ZZ[\tau]$. By
Proposition~\ref{prop:local}, $\Phi_d^{a_d-\Eb(d)}$ divides $N$ in $\QQ[\tau]$ when $a_d>\Eb(d)$, hence in $\ZZ[\tau]$ by
Gauss's lemma, as $\Phi_d$ is monic.
\end{proof}

% ===========================================================================
\section{The size of the denominator}\label{sec:size}
% ===========================================================================

From now on $0<\lambda\le1$ and $M=\lfloor\lambda K\rfloor$. We bound $\sum_d\eu(d)\Eb(d)$, where $\eu$ is Euler's
function.

\subsection{Counting functions}
\begin{lemma}\label{lem:count}
For $x\ge1$ let $T(x)$ be the sum of $\eu(n)$ over $n\le x$, and let $\mathrm{Od}(x)$, $F_4(x)$, $T_{3\nmid}(x)$,
$T_{3\mid}(x)$ be the same sums restricted to $n$ odd, $4\mid n$, $3\nmid n$, $3\mid n$. Then
\begin{gather*}
T(x)=\tfrac3{\pi^2}x^2+E_T,\quad|E_T|\le\tfrac x2\log x+\tfrac{13}8x;\\
\mathrm{Od}(x)=\tfrac2{\pi^2}x^2+E_{\mathrm{Od}},\quad|E_{\mathrm{Od}}|\le4x(\log x+2);\\
F_4(x)=\tfrac1{2\pi^2}x^2+E_4,\quad|E_4|\le5x(\log x+2);\\
T_{3\mid}(x)=\beta x^2+O(x\log x),\qquad T_{3\nmid}(x)=ax^2+O(x\log x),
\end{gather*}
with $a=9/(4\pi^2)$ and $\beta=3/(4\pi^2)$. The class $n\equiv2\bmod4$ has counting function $\mathrm{Od}(x/2)$.
\end{lemma}
\begin{proof}
$T(x)=\sum_{d\le x}\mu(d)S(\lfloor x/d\rfloor)$ with $S(n)=n(n+1)/2$; with $y=x/d$, $S(\lfloor y\rfloor)=y^2/2+e$,
$|e|\le y/2+\frac18$, and $|\sum_{d>x}\mu(d)/d^2|\le2/x$ \cite[Theorem~330]{HW}. Since $\eu(2m)=\eu(m)$ for odd $m$ and
$2\eu(m)$ for even $m$, $T(x)=\mathrm{Od}(x)+\mathrm{Od}(x/2)+2(T(x/2)-\mathrm{Od}(x/2))$, so
$\mathrm{Od}(x)=\sum_{j\ge0}[T(x/2^j)-2T(x/2^{j+1})]$; with $|E_T(y)|\le y(\log^+x+2)$ for $y\le x$ (for $y<1$, $T=0$ and
$|E_T|<y$) this gives the bound for $\mathrm{Od}$. Then $F_4(x)=2(T(x/2)-\mathrm{Od}(x/2))$. Similarly, since
$\eu(3e)=2\eu(e)$ for $3\nmid e$ and $3\eu(e)$ for $3\mid e$, $T_{3\mid}(x)=2T(x/3)+T_{3\mid}(x/3)$, which iterates
to $T_{3\mid}(x)=2\sum_{k\ge1}T(x/3^k)=\beta x^2+O(x\log x)$, and $T_{3\nmid}=T-T_{3\mid}$.
\end{proof}

Numerically $T_{3\nmid}(y)/y^2=0.22797265$ and $T_{3\mid}(y)/y^2=0.07599091$ at $y=10^7$. [Numerical]

\begin{lemma}[Abel summation]\label{lem:abel}
Let $\Phi(u)=\varkappa u^2+E(u)$ be the counting function of $\eu$ on a set of integers, and let $g$ be continuous and
piecewise affine on $[u_0,U]$ with $g(U)=0$. Then
\begin{multline*}
\sum_{u_0<n\le U}\eu(n)g(n)\le\int_{u_0}^U2\varkappa u\,g(u)\,du\\+|g(u_0)||E(u_0)|+\int_{u_0}^U|g'(u)||E(u)|\,du .
\end{multline*}
\end{lemma}
\begin{proof}
Stieltjes integration by parts gives
\[
\sum_{u_0<n\le U}\eu(n)g(n)=-g(u_0)\Phi(u_0)-\int_{u_0}^Ug'\Phi\,du,
\]
and the same identity with $\varkappa u^2$ in place of $\Phi$; subtract. No loss arises at the breakpoints, because $g$ is continuous.
\end{proof}

\subsection{The case-A weight}
For $f\in\{3,4\}$ let $w_A^{(f)}\colon(0,f]\to\RR$ be the continuous function with
\[
w_A^{(f)}(x)=\begin{cases}A_m+B_mx,&\frac1{m+1}\le x\le\frac1m,\ m\ge3,\\
\min\bigl(2,\,3-\frac{2f+1}fx\bigr),&\frac13\le x\le\frac12,\\
\min\bigl(2-\frac xf,\,3-\frac{f+2}fx\bigr),&\frac12\le x\le1,\\
2\bigl(1-\frac xf\bigr),&1\le x\le f,\end{cases}
\]
where $A_m=c(m+1)-c(m)$ and $B_m=(m+1)c(m)-m\,c(m+1)$, so that $w_A^{(f)}(1/m)=c(m)/m$. The pieces match at $\frac13$,
$\frac12$ and $1$, and $w_A^{(f)}(f)=0$. The breakpoints inside $[\frac13,1]$ are $x=\frac f{2f+1}$ and $x=\frac f{f+1}$,
that is $\frac37,\frac34$ for $f=3$ and $\frac49,\frac45$ for $f=4$; for $f=3$ this is the function $w_A$ of
\cite{KriX3}.

\begin{lemma}\label{lem:wA}
\textup{(i)} For $f\mid d$, $d=ft$, the weight $W_A(d)$ is given exactly by: $W_A(d)=M A_{q'}+dB_{q'}$ if $q'\ge3$;
$W_A(d)=\min(2M,\,3M-(2f+1)t+1)$ if $q'=2$; $W_A(d)=\min(2M-t+1,\,3M-(f+2)t+2)$ if $q'=1$; $W_A(d)=2(M-t+1)_+$ if
$d\ge M$. In particular
\begin{gather*}
0\le W_A(d)-M\,w_A^{(f)}(d/M)\le2\quad(f\mid d\le fM),\\
W_A(d)=0\quad(d\ge fM+f).
\end{gather*}
\textup{(ii)} $w_A^{(f)}(x)\le\frac1{4x}+\frac94$ on $(0,f]$. For $m\ge3$,
\[
0<\frac{c(m+1)}{m+1}-\frac{c(m)}m\le\frac{15}{56},\qquad0<\frac{c_B(m+1)}{m+1}-\frac{c_B(m)}m\le\frac3{10},
\]
so the variation of $M\,w_A^{(f)}(u/M)$, and that of $M\,w(u/M)$ for any function $w$ affine on each
$[\frac1{m+1},\frac1m]$ with $w(\frac1m)=c_B(m)/m$, on each interval $u\in[\frac M{m+1},\frac Mm]$, $m\ge3$, is at most
$M/3$.
\end{lemma}
\begin{proof}
(i) For $q'\ge3$ there are no exceptions ($\max(0,2-q')=\max(0,3-q')=0$ in \eqref{eq:WAclosed}), and
$MA_{q'}+dB_{q'}=(M-dq')c(q'+1)+(d(q'+1)-M)c(q')=r'c(q'+1)+(d-r')c(q')$. For $q'=2$, \eqref{eq:WAclosed} gives
$6r'+4(d-r')-\max(0,t-1-r')=2M-\max(0,t-1-r')$. For $q'=1$ it gives $4r'+2(d-r')-\min(t-1,r')-2\max(0,t-1-r')$. In both
cases the two affine expressions differ by exactly $r'-(t-1)$, so the formula is the minimum of the two, and they agree
where $r'=t-1$. (For $f=3$: at $M=4t-1$ both $q'=1$ branches equal $7t-1$, and at $M=7t-1$ both $q'=2$ branches equal
$14t-2$.) For $d\ge M$ it is \eqref{eq:A1}. Comparing with $M\,w_A^{(f)}(d/M)$, which is $MA_{q'}+dB_{q'}$,
$\min(2M,3M-(2f+1)t)$, $\min(2M-t,3M-(f+2)t)$ and $2(M-t)$ on the four ranges, the differences lie in $\{0\}$, $[0,1]$,
$[1,2]$ and $[0,2]$; and $W_A(d)=0$ for $t\ge M+1$.

(ii) On $[\frac1{m+1},\frac1m]$, $m\ge3$, $w_A^{(f)}$ lies between $c(m)/m$ and $c(m+1)/(m+1)$, and $c(n)/n\le n/4+1+1/n\le
n/4+2$ with $n\le1/x+1$. For $x\ge\frac13$, $w_A^{(f)}\le2$.

For the differences write $c(n)=((n+2)^2-\ve_n)/4$ and $c_B(n)=((n-1)^2-\ve'_n)/4$, with $\ve_n=1$ for odd $n$, $\ve'_n=1$
for even $n$, and $0$ otherwise. Then
\[
\frac{c(n)}n=\frac14\Bigl(n+4+\frac{4-\ve_n}n\Bigr),\qquad\frac{c_B(n)}n=\frac14\Bigl(n-2+\frac{1-\ve'_n}n\Bigr).
\]
Hence $c(m+1)/(m+1)-c(m)/m$ equals $\frac14+\frac{m-3}{4m(m+1)}$ for odd $m$ and $\frac14-\frac{m+4}{4m(m+1)}$ for even
$m$. Both are positive for $m\ge3$; the first is largest at $m=7$, where it is $\frac14+\frac1{56}=\frac{15}{56}$, and
the second is $<\frac14$. Likewise $c_B(m+1)/(m+1)-c_B(m)/m$ equals $\frac14+\frac1{4(m+1)}$ for even $m$ and
$\frac14-\frac1{4m}$ for odd $m$, positive for $m\ge3$ and largest at $m=4$, where it is $\frac3{10}$. Since
$w_A^{(f)}$ is affine on $[\frac1{m+1},\frac1m]$ with $w_A^{(f)}(\frac1m)=c(m)/m$, the variation of $M\,w_A^{(f)}(u/M)$
on the piece $m$ is $M\bigl(c(m+1)/(m+1)-c(m)/m\bigr)\le\frac{15}{56}M\le M/3$, and in the same way it is at most
$\frac3{10}M$ for $c_B$.
\end{proof}

\subsection{\texorpdfstring{The constant for $\chi_{-3}$}{The constant for chi(-3)}}
Let $w_B\colon(0,\infty)\to\RR$ be continuous, affine on each $[\frac1{m+1},\frac1m]$, $m\ge3$, with $w_B(\frac1m)=c_B(m)/m$,
affine on $[\frac13,\frac12]$ from $\frac13$ to $0$, and $0$ on $[\frac12,\infty)$; this is the $w_B$ of \cite{KriX3}.
Then $W_B(d)=M\,w_B(d/M)$ exactly: for $q'\ge3$ by the computation of Lemma~\ref{lem:wA}(i) with $c_B$, for $q'=2$ because
$W_B=r'=M-2d$, and for $q'\le1$ both sides vanish. Put
\begin{gather*}
I_A=\int_0^3x\,w_A^{(3)}(x)\,dx,\qquad I_B=\int_0^1x\,w_B(x)\,dx,\\
C_{D_{-3}}(\lambda)=\lambda^3\bigl(2\beta I_A+2aI_B\bigr)+\frac a3(2-\lambda)^3 .
\end{gather*}
Case A is summed over $3\mid d$ (density $\beta$) and case B over $3\nmid d$ (density $a$), both in the variable $d$.

\begin{lemma}\label{lem:sumD3}
For $\chi_{-3}$, $\sum_d\eu(d)\Eb(d)\le C_{D_{-3}}(\lambda)K^3+O(K^2\log^2K)$ and $\sum_d\Eb(d)=O(K^2\log K)$.
\end{lemma}
\begin{proof}
\emph{Case A} ($3\mid d$). By Lemma~\ref{lem:wA}(i),
\[
\sum_{3\mid d}\eu(d)\Eb(d)\le\sum_{3\mid d\le3M}\eu(d)M\,w_A^{(3)}(d/M)+2T_{3\mid}(3M).
\] Apply Lemma~\ref{lem:abel} to the class $3\mid n$ ($\varkappa=\beta$) with
$g(u)=Mw_A^{(3)}(u/M)$ on $[u_0,3M]$, $u_0=3$, and treat $d=3$ separately ($\Eb(3)\le M^2/12+O(M)$ by
Lemma~\ref{lem:wA}(ii)). The main term is at most $2\beta M^3\int_{u_0/M}^3xw_A^{(3)}\le2\beta I_AM^3$. The boundary term is
$O(M^2)$. The variation of $g$ is $\le M/3$ on each piece $u\in[M/(m+1),M/m]$, where the error
$E_{3\mid}$ of $T_{3\mid}$ is $O((M/m)\log M)$,
and $O(M)$ on $u\ge M/3$, where $E_{3\mid}=O(M\log M)$; so $\int|g'||E_{3\mid}|=O(M^2\log^2M)$. The deviation
term is $2T_{3\mid}(3M)=O(M^2)$.

\emph{Case B, clusters} ($3\nmid d$). $W_B(d)=Mw_B(d/M)$, and $W_B(d)=0$ for $d\ge M/2$. Apply Lemma~\ref{lem:abel} to
the class $3\nmid n$ ($\varkappa=a$) with $g(u)=Mw_B(u/M)$ on $[u_0,M/2]$, $u_0=2$; $g$ is continuous, piecewise
affine and $g(M/2)=0$. The orders $d=1,2$ are treated separately: $W_B(1)=c_B(M)\le M^2/4$ and $W_B(2)\le M^2/8$, so
they contribute $O(K^2)$. The main term is at most $2aM^3\int_{2/M}^1xw_B\le2aI_BM^3$. The boundary term is
$|g(2)||E_{3\nmid}(2)|=O(M^2)$, since $g(2)=W_B(2)$. Since $w_B\le\frac1{4x}$ and, by Lemma~\ref{lem:wA}(ii), the
variation of $g$ on each piece $u\in[M/(m+1),M/m]$ is $\le M/3$, the integral $\int|g'||E_{3\nmid}|$ is
$O(M^2\log^2M)$ as in case A ($g$ is affine of variation $O(M)$ on $[M/3,M/2]$). So the clusters give
$2aI_BM^3+O(M^2\log^2M)$.

\emph{Case B, rank part.} With $L=2K-M-1$, $\rho_d=(L-d)_+$ and $\sum_{3\nmid d\le L}\eu(d)(L-d)=\int_0^LT_{3\nmid}(y)\,dy=
\frac a3L^3+O(L^2\log L)$.

Since $M^3=\lambda^3K^3+O(K^2)$ and $L\le(2-\lambda)K$, the three parts give the first claim. For the second,
$\Eb(d)\le M^2/(4d)+O(M)$ in case A and $\Eb(d)\le M^2/(4d)+2K$ in case B, and $\Eb(d)=0$ for $d>\max(3M+2,2K)$.
\end{proof}

The two series in $I_A$ and $I_B$ are summed in closed form. Lemma~\ref{lem:J} is also used for $\chi_{-4}$.

\begin{lemma}\label{lem:J}
$J:=\sum_{m\ge3}\int_{1/(m+1)}^{1/m}x\,(A_m+B_mx)\,dx=\frac{\pi^2}{48}-\frac1{18}$.
\end{lemma}
\begin{proof}
Write $c(m)=((m+2)^2-\ve_m)/4$ with $\ve_m=1$ for odd $m$ and $0$ for even $m$. The terms with $m=2k$ ($k\ge2$) and
$m=2k+1$ ($k\ge1$) have the partial fraction decompositions
\begin{gather*}
\frac1{12k}+\frac1{8k^2}+\frac1{24k^3}-\frac1{6(2k+1)}-\frac5{12(2k+1)^2}-\frac1{4(2k+1)^3},\\
\frac1{6(2k+1)}+\frac7{12(2k+1)^2}+\frac1{4(2k+1)^3}\\
-\frac1{12(k+1)}-\frac1{8(k+1)^2}-\frac1{24(k+1)^3}.
\end{gather*}
In the partial sums the terms in $k$ and $k+1$ telescope (up to $O(1/N)$), the terms $1/(2k+1)$ leave $\frac1{18}$, the
terms $(2k+1)^{-2}$ give $\frac16(\frac{\pi^2}8-\frac{10}9)+\frac7{108}$, and the terms $(2k+1)^{-3}$ give $\frac1{108}$.
The total is $\frac{\pi^2}{48}+\frac{6-20+7+1}{108}=\frac{\pi^2}{48}-\frac1{18}$.
\end{proof}

The partial fraction decompositions were obtained with computer algebra and checked by a second, independent
computation; the exact partial sum to $m=10^5$ plus rigorous tail bounds gives $J\in[0.150061202750,0.150061202900]$,
and $\frac{\pi^2}{48}-\frac1{18}=0.1500612028\ldots$ [Numerical].

\begin{lemma}\label{lem:JB}
$J_B:=\sum_{m\ge3}\int_{1/(m+1)}^{1/m}x\,w_B(x)\,dx=\frac{\pi^2}{144}-\frac7{648}$.
\end{lemma}
\begin{proof}
Write $c_B(m)=((m-1)^2-\ve'_m)/4$ with $\ve'_m=1$ for even $m$ and $0$ for odd $m$, so $c_B(2k)=k(k-1)$ and
$c_B(2k+1)=k^2$. On $[\frac1{m+1},\frac1m]$, $w_B(x)=A'_m+B'_mx$ with $A'_m=c_B(m+1)-c_B(m)$, $B'_m=(m+1)c_B(m)-m\,c_B(m+1)$.
The terms with $m=2k$ ($k\ge2$) and $m=2k+1$ ($k\ge1$) have the partial fraction decompositions
\begin{gather*}
\frac1{12k}-\frac1{24k^2}-\frac1{6(2k+1)}+\frac1{4(2k+1)^2}-\frac1{12(2k+1)^3},\\
\frac1{6(2k+1)}-\frac1{4(2k+1)^2}+\frac1{12(2k+1)^3}-\frac1{12(k+1)}+\frac1{12(k+1)^2}.
\end{gather*}
Sum both over $k\le N$. The terms in $2k+1$ cancel except those of the odd branch at $k=1$, which give
$\frac1{18}-\frac1{36}+\frac1{324}=\frac5{162}$. The terms in $k$ and $k+1$ give
$\sum_{k=2}^N\frac1{24k^2}+O(1/N)\to\frac1{24}(\frac{\pi^2}6-1)$. The total is
$\frac{\pi^2}{144}-\frac1{24}+\frac5{162}=\frac{\pi^2}{144}-\frac7{648}$.
\end{proof}

\begin{proposition}\label{prop:CD3}
\textup{(i)} $I_A=\frac{13723}{4704}+\frac{\pi^2}{48}$ and $I_B=\frac{\pi^2}{144}$, hence
\[
C_{D_{-3}}(\lambda)=\Bigl(\frac1{16}+\frac{13723}{3136\pi^2}\Bigr)\lambda^3+\frac3{4\pi^2}(2-\lambda)^3 .
\]
\textup{(ii)} $C_{D_{-3}}(\frac78)=\frac{343}{8192}+\frac{r_3}{\pi^2}$ with $r_3=\frac{131053}{32768}$, and
$C_{D_{-3}}(\frac78)<\frac1{12}+\frac12(\frac78)^2=\frac{179}{384}$ if and only if
$\pi^2>\frac{393159}{41708}=9.42646\ldots$; in particular it holds. Numerically
\begin{gather*}
C_{D_{-3}}(\tfrac78)=0.4470961022912381579905\ldots,\\
C_{D_{-3}}(\tfrac78)-\tfrac{179}{384}=-0.0190497310420951753\ldots .
\end{gather*}
\end{proposition}
\begin{proof}
(i) On $[\frac13,3]$ the integrals of $x\,w_A^{(3)}$ are $\int_{1/3}^{3/7}=\frac{32}{441}$, $\int_{3/7}^{1/2}=\frac4{63}$,
$\int_{1/2}^{3/4}=\frac{161}{576}$, $\int_{3/4}^1=\frac{193}{576}$, $\int_1^3=\frac{20}9$, with sum $\frac{41953}{14112}$; adding
Lemma~\ref{lem:J} gives $I_A=\frac{41953}{14112}-\frac1{18}+\frac{\pi^2}{48}=\frac{13723}{4704}+\frac{\pi^2}{48}$. On
$[\frac13,\frac12]$, $\int x(1-2x)\,dx=\frac7{648}$, and $w_B=0$ on $[\frac12,1]$; adding Lemma~\ref{lem:JB} gives
$I_B=\frac{\pi^2}{144}$. With $2\beta=\frac3{2\pi^2}$ and $2a=\frac9{2\pi^2}$:
$2\beta I_A+2aI_B=\frac1{32}+\frac{3\cdot13723}{2\cdot4704\,\pi^2}+\frac1{32}=\frac1{16}+\frac{13723}{3136\pi^2}$, and
$\frac a3=\frac3{4\pi^2}$. (ii) Exact rational arithmetic: $(\frac78)^3\cdot\frac{13723}{3136}+\frac34(\frac98)^3=\frac{131053}{32768}$ and
$\frac{131053}{32768}\big/\bigl(\frac{179}{384}-\frac{343}{8192}\bigr)=\frac{393159}{41708}$. With $\pi>3.14159265$ the margin is
$<-0.0190497$. The decimal values are Arb balls of radius $<10^{-40}$.
\end{proof}
The partial fractions of Lemmas~\ref{lem:J} and~\ref{lem:JB} were computed with computer algebra and checked against
the floor formulas for $c$ and $c_B$ and by reconstruction. Proposition~\ref{prop:CD3} was also recomputed in Arb
directly from the weight functions: each tail, from the same partial fractions, as a sum of Hurwitz zeta and digamma
values (enclosures of radius $<10^{-30}$, overlapping the closed forms), and, as a cross-check that uses no partial fractions,
as an exact partial sum over $3\le m\le2\cdot10^5$ with explicit two-sided tail bounds, giving
$J\in[0.15006120278,0.15006120281]$ and $J_B\in[0.0577364503099,0.0577364503288]$. The same code on the weights of
$\chi_{-4}$ reproduces Proposition~\ref{prop:CD4} exactly. [Numerical]

\begin{remark}[Relation with Theorem X3]\label{rem:X3third}
In \cite{KriX3} the constant is $C_{X3}(\lambda)=\lambda^3(2aI_A+18\beta I_B)+3\beta(2-\lambda)^3$, with the same $I_A,I_B$:
there case A runs over $3\nmid d$ and case B over $d=3e$ in the variable $e$. Since $a=3\beta$, we have
$2\beta I_A=\frac13\cdot2aI_A$, $2aI_B=\frac13\cdot18\beta I_B$ and $\frac a3=\frac13\cdot3\beta$, so
\begin{equation}\label{eq:third}
C_{D_{-3}}(\lambda)=\tfrac13C_{X3}(\lambda),\qquad\text{and the budget }\tfrac1{12}+\tfrac12\lambda^2=\tfrac13\bigl(\tfrac14+\tfrac32\lambda^2\bigr).
\end{equation}
Proposition~\ref{prop:CD3} does not use \cite{KriX3}; it agrees with the enclosure $C_{X3}(\frac78)\le1.3412884$ given
there, and with the closed form $C_{X3}(\lambda)=(\frac3{16}+\frac{41169}{3136\pi^2})\lambda^3+\frac9{4\pi^2}(2-\lambda)^3$.
\end{remark}

\begin{remark}[Further numerics]\label{rem:closedD3}
An independent evaluation (mpmath, 40 digits) gives $I_A=3.1229211801247\ldots$, $I_B=0.0685389194520\ldots$ and the
same value of $C_{D_{-3}}(\frac78)$ to $20$ digits. Direct summation of $\sum_d\eu(d)\Eb(d)/K^3$ with
$M=\lfloor7K/8\rfloor$ gives $0.4478146,\dots,0.4470968$ for $K=1000\cdot2^j$, $j=0,\dots,10$, decreasing towards
$0.4470961$. The margin is minimal at $\lambda\approx0.8757$; it is $-0.00147$ at $\lambda=1$. [Numerical]
\end{remark}

\subsection{\texorpdfstring{The constant for $\chi_{-4}$}{The constant for chi(-4)}}
For $2/3\le\lambda\le1$ let $e_B(y)=\min\bigl(1,(\lambda-2y)_++(2-\lambda-y)_+\bigr)$, i.e.\ $e_B=1$ on $[0,\frac13]$,
$2-3y$ on $[\frac13,\frac\lambda2]$, $2-\lambda-y$ on $[\frac\lambda2,2-\lambda]$, and $0$ beyond. Put
\begin{gather*}
I_A^{(4)}=\int_0^4x\,w_A^{(4)}(x)\,dx,\qquad S_B(\lambda)=\int_0^\infty y\,e_B(y)\,dy,\\
C_{D_{-4}}(\lambda)=\frac{\lambda^3}{\pi^2}I_A^{(4)}+\frac4{\pi^2}S_B(\lambda).
\end{gather*}

\begin{proposition}\label{prop:CD4}
\textup{(i)} $I_A^{(4)}=\frac{254441}{48600}+\frac{\pi^2}{48}$, $S_B(\lambda)=\frac{\lambda^3}{24}+\frac{(2-\lambda)^3}6-\frac1{54}$,
and hence, for $\frac23\le\lambda\le1$,
\[
C_{D_{-4}}(\lambda)=\frac{\lambda^3}{48}+\frac1{\pi^2}\Bigl[\frac{262541}{48600}\lambda^3+\frac23(2-\lambda)^3-\frac2{27}\Bigr].
\]
\textup{(ii)} $C_{D_{-4}}(\frac45)=\frac4{375}+\frac{r_1}{\pi^2}$ with $r_1=\frac{2918878}{759375}$, and
$C_{D_{-4}}(\frac45)<\frac1{12}+\frac12(\frac45)^2=\frac{121}{300}$ if and only if $\pi^2>\frac{11675512}{1192725}=9.78893\ldots$;
in particular it holds. Numerically $C_{D_{-4}}(\frac45)=0.4001240149696521345\ldots$ and the margin is
$-0.0032093183636811988\ldots$.
\end{proposition}
\begin{proof}
(i) On $[\frac13,4]$ the integrals of $x\,w_A^{(4)}$ are $\int_{1/3}^{4/9}=\frac7{81}$, $\int_{4/9}^{1/2}=\frac{395}{7776}$,
$\int_{1/2}^{4/5}=\frac{1431}{4000}$, $\int_{4/5}^1=\frac{37}{125}$, $\int_1^4=\frac92$; their sum minus $\frac1{18}$ is
$\frac{254441}{48600}$, and the rest is Lemma~\ref{lem:J}. $S_B$ is $\frac1{18}+\int_{1/3}^{\lambda/2}y(2-3y)\,dy+
\int_{\lambda/2}^{2-\lambda}y(2-\lambda-y)\,dy$. Then $\frac{254441}{48600}+\frac4{24}=\frac{262541}{48600}$ and
$\frac4{54}=\frac2{27}$. (ii) Exact rational arithmetic; with $\pi>3.14159$ the margin is $<-0.0032087$. The decimal
values are Arb balls of radius $<10^{-26}$.
\end{proof}

\begin{lemma}\label{lem:sumD4}
For $\chi_{-4}$ and $\lambda=\frac45$, $\sum_d\eu(d)\Eb(d)\le C_{D_{-4}}(\lambda)K^3+\mathrm{Err}(K)$ with
$\mathrm{Err}(K)=\frac53M^2\log^2M+O(M^2\log M)$, every constant explicit; and $\sum_d\Eb(d)=O(K^2\log K)$.
\end{lemma}
\begin{proof}
\emph{Pointwise bounds.} For $4\mid d$, $0\le\Eb(d)-Mw_A^{(4)}(d/M)\le2$ and $\Eb(d)=0$ for $d\ge4M+4$
(Lemma~\ref{lem:wA}). For odd $d$, $\Eb(d)\le K\,e_B(d/K)$, since $M\le\lambda K$ and $2K-M-1\le(2-\lambda)K$. For
$d\equiv2\bmod4$, $\Eb(d)=0$.

\emph{Case A.} Apply Lemma~\ref{lem:abel} to $F_4$ ($\varkappa=\frac1{2\pi^2}$) with $u_0=4$, $U=4M$,
$g(u)=Mw_A^{(4)}(u/M)$. The term $d=4$ is at most $2(M^2/16+9M/4+2)$; the boundary term is at most
$(M^2/16+9M/4)\cdot20(\log4+2)$. On the pieces $m\ge3$ the variation of $g$ is $\le M/3$ and $|E_4|\le5(M/m)(\log M+2)$,
which sums to at most $\frac53M^2(\log M+2)\log M$. On $x\ge\frac13$ the variation of $g$ is $2M$ and
$|E_4|\le20M(\log M+\log4+2)$, giving at most $40M^2(\log M+3.39)$. The deviation term is $2F_4(4M)\le2M(M+1)$. The main
term is $\frac{M^3}{\pi^2}\int_{4/M}^4xw_A^{(4)}\le\frac{\lambda^3}{\pi^2}I_A^{(4)}K^3$.

\emph{Case B.} $g(u)=Ke_B(u/K)$ is non-increasing from $K$ to $0$ on $[0,(2-\lambda)K]$, so Lemma~\ref{lem:abel} with
$\mathrm{Od}$ ($\varkappa=\frac2{\pi^2}$, $u_0\to0$) gives the main term $\frac{4K^3}{\pi^2}S_B(\lambda)$ and an error at
most $K\max_{u\le2K}|E_{\mathrm{Od}}(u)|\le8K^2(\log2K+2)$.

\emph{Case C} contributes $0$. Finally $\sum_d\Eb(d)\le\frac{M^2}{16}(1+\log M)+(\frac94M+2)M+K^2$.
\end{proof}

The error is $\mathrm{Err}(K)/K^3=7.8\cdot10^{-4}$ at $K=1\,024\,000$ and is below the margin $3.2\cdot10^{-3}$ for all
$K\ge2.56\cdot10^5$; the true excess there is $7.2\cdot10^{-7}$. Direct summation with the exact $\Eb$ and the exact
finite-$K$ budget $\frac{K^3-K}{12}+\frac{M(M+1)}2(K-1)$ gives the margins $-0.002543$, $-0.003199$, $-0.003209$ (after
Richardson extrapolation) at $K=1000$, $64\,000$, and $K\to\infty$. [Numerical]

\begin{center}
\small
\begin{tabular}{lll}
\toprule
piece of $C_{D_{-4}}(\frac45)$ & formula & value\\
\midrule
case A, $x\ge1$ & $\frac92\lambda^3/\pi^2$ & $0.233444$\\
case A, $x<1$ & $\lambda^3(I_A^{(4)}-\frac92)/\pi^2$ & $0.048817$\\
case B, rank part & $\frac23(2-\lambda)^3/\pi^2$ & $0.116722$\\
case B, clusters & $4(\frac{\lambda^3}{24}-\frac1{54})/\pi^2$ & $0.001141$\\
case C & $0$ & $0$\\
\midrule
total & & $0.4001240$\\
budget $\frac1{12}+\frac12\lambda^2$ & & $0.4033333$\\
\bottomrule
\end{tabular}
\end{center}
The margin is negative exactly for $\lambda\in(0.74590,0.85361)$, with optimum $\lambda\approx0.8004$ (margin
$-0.0032095$).

\begin{proposition}\label{prop:size}
Let $C_K(b)=\prod_d\Phi_d(b)^{\Eb(d)}$. Then $\log C_K(b)\le\bigl(C(\lambda)+o(1)\bigr)K^3\log b$, with
$C=C_{D_{-3}}$, $\lambda=\frac78$ for $\chi_{-3}$ and $C=C_{D_{-4}}$, $\lambda=\frac45$ for $\chi_{-4}$; the $o(1)$ is
uniform in $b\ge2$.
\end{proposition}
\begin{proof}
For $d\ge2$, $\Phi_d(b)=b^{\eu(d)}\prod_{c\mid d}(1-b^{-c})^{\mu(d/c)}$, so $\log\Phi_d(b)\le\eu(d)\log b+C_0$ with
$C_0=\sum_{c\ge1}|\log(1-2^{-c})|<1.25$; and $\Phi_1(b)=b-1<b$. So $\log C_K(b)\le\log b\sum_d\eu(d)\Eb(d)+C_0\sum_d\Eb(d)$,
and Lemmas~\ref{lem:sumD3} and~\ref{lem:sumD4} conclude.
\end{proof}

% ===========================================================================
\section{\texorpdfstring{Proofs of Theorems~\ref{thm:D3} and~\ref{thm:D4}}{Proofs of the theorems}}\label{sec:proof}
% ===========================================================================

Let $\lambda=\frac78$ for $\chi_{-3}$ and $\lambda=\frac45$ for $\chi_{-4}$, and $M=M_K=\lfloor\lambda K\rfloor$; this
sequence satisfies \eqref{eq:MK}. Suppose $\xi=u/n$ with $u\in\ZZ$, $n\ge1$. Let $K$ be in the infinite set of
Proposition~\ref{prop:nonvan} and put
\[
P_K(X)=C_K(b)\,\kappa^{-(K-1)}\,\Delta_K(X),\qquad Y_K=n^MP_K(u/n).
\]

\emph{$P_K$ has integer coefficients.} Fix a coefficient $c_j$ of $\Delta_K$ and a prime $p$. If $p\mid b$, then
$\kappa^{-(K-1)}c_j\in\ZZ_{(p)}$ by Proposition~\ref{prop:badic}, and $C_K(b)\in\ZZ$. If $p\nmid b$: by
Corollary~\ref{cor:global}, $C_K(\tau)c_j(\tau)\in\ZZ[\tau^{\pm1}]$, and no $\Phi_d$ vanishes at $\tau=1/b$. Since
$\Phi_d(1/b)=\pm b^{-\eu(d)}\Phi_d(b)$ (also for $d=1$), $C_K(b)c_j\in\ZZ[1/b]\subseteq\ZZ_{(p)}$, and $\kappa$ is a power of
$b$. So $P_K\in\ZZ[X]$, $\deg P_K\le M$, and $Y_K\in\ZZ$.

\emph{$Y_K\ne0$}, since $Y_K=n^MC_K(b)\kappa^{-(K-1)}\Delta_K(\xi)$ and $\Delta_K(\xi)\ne0$.

\emph{$|Y_K|<1$ for large $K$.} By Propositions~\ref{prop:decay}, \ref{prop:badic} and~\ref{prop:size},
\begin{align*}
\log|Y_K|&\le M\log n+\log C_K(b)-(K-1)\tfrac{M(M+1)}2\log b+\log|\Delta_K(\xi)|\\
&\le\Bigl(C(\lambda)-\tfrac12\lambda^2-\tfrac1{12}+o(1)\Bigr)K^3\log b .
\end{align*}
By Propositions~\ref{prop:CD3} and~\ref{prop:CD4} the bracket is $\le-0.0190+o(1)$ for $\chi_{-3}$ and
$-0.0032093\ldots+o(1)$ for $\chi_{-4}$. The right side tends to $-\infty$, contradicting $|Y_K|\ge1$. \qed

\begin{remark}
All error terms are $o(K^3\log b)$ for fixed $b$; the term $M\log n$ is $O(K)$ for the fixed hypothetical denominator
$n$, and the $O(K^2)$ of Proposition~\ref{prop:decay} does not depend on $b$ or $M$. The proof is asymptotic. At
accessible $K$ the certified total $\log(C_K(b)\kappa^{-(K-1)}|\Delta_K(\xi)|)/(K^3\log b)$ for $\chi_{-3}$, $b=2$, is
$+0.0234$, $-0.0070$, $-0.0109$ at $K=8,16,20$ ($M=\lfloor7K/8\rfloor$) and about $-0.015$ at $K=28$, approaching
$-0.019$ from above. For $\chi_{-4}$ it is still positive: $+0.0158$ ($b=2$, $K=24$, $M=19$), $+0.0114$ ($b=2$, $K=28$,
$M=22$), $+0.0181$ ($b=3$, $K=20$, $M=16$). [Numerical]
\end{remark}

% ===========================================================================
\section{Controls and numerical checks}\label{sec:remarks}
% ===========================================================================

Each step of the argument was tested on a \emph{control}, a variant for which the conclusion is false or a bound must
fail; each control fails at the step named. All statements in this section are [Numerical]; the determinants and pole
orders are exact (rational or modular arithmetic), and $\Delta_K(\xi)$ was evaluated in interval arithmetic with at least
$2\log_2(\text{height})+4000$ bits.

\begin{remark}[Controls]\label{rem:controls}
(1) \emph{Telescoped kernel} $R(x)-R(qx)$, for which $L_{\mathrm{ctl}}(h)=(\Theta h)(q)$ and the target $R(q)$ is
rational. It fails at the nonvanishing step: $\cF_{\mathrm{ctl}}(z)=z^{-1}R(q/z)$ is rational, the form
$(f,g)\mapsto L_{\mathrm{ctl}}(fg/D_M)$ sees only the $1$-jets at $\ve^{\pm1}q$ and has rank $\le4$, and
$\Delta_K(R(q))=0$ exactly for $K=5,\dots,12$ ($b=2,3$; two values of $M$), for both characters.

(2) \emph{Planted rationals} $X_0=\lfloor\xi b^D\rfloor/b^D$. The polynomial $\Delta_K(X)$ does not depend on the
target, but Proposition~\ref{prop:decay} applies only at $\xi$. The final inequality fails: for $\chi_{-3}$ ($b=2$,
$K=24$, $M=20$) the total exponent moves from $-0.0471$ at $\xi$ (primitive normaliser) to $+0.451$, $+0.409$, $+0.237$
for $D=10,40,200$; for $\chi_{-4}$ ($b=2$, $K=24$, $M=19$, certified normaliser) from $+0.016$ to $+0.485$, $+0.446$,
$+0.279$.

(3) \emph{Breaking the symmetry}: the kernel $R+R_0$ (weight $\chi(k)(k+1)$), which violates $R(1/y)=-R(y)$ but has the
same pole sets. For $\chi_{-3}$ the period sum of Lemma~\ref{lem:period} becomes $d\chi(d)/3\ne0$, and the bound
$W_B(d)+\rho_d$ is violated in $88$ triples $(K,M,d)$, all with $3\nmid d<M$, and never in case A or at $d\ge M$. For
$\chi_{-4}$, $\Psi_\ell(x,0)$ acquires the term $(\chi(d)/d)(\arctan(x^{-d})-\pi/4)$, with a simple zero at $\rho_\ell$, and
(B2) fails: the case-B bound is violated $69$ times for $K\le12$ (exact orders), while the ``simple-zero'' bound
$\min(K,(M-d)_++\rho_d)$ always holds. Case A and case C are unaffected, as predicted.

(4) \emph{Case A}: the weight $\chi(k)k^2$ (triple tail poles) violates $W_A$ in essentially all triples and fails at
Lemma~\ref{lem:local}(b) ``the pole is double''. Moving the tail poles (a character modulo $9$ for $f=3$, $\chi_{-8}$ for
$f=4$) violates $W_A$ exactly at the orders where the least polar $n$ is smaller than $d/f$, and the violating entries
are exactly the exception entries: the exception rule is as strong as the location statement of
Lemma~\ref{lem:local}(b), and not slack.

(5) \emph{Case C}: the moments of $\chi_{-4}$ combined with tails built from $R(y)+R_0(y^2)$ in place of $R(y)$. Since
$R_0(y^2)$ has poles only at the primitive $8$-th roots of unity, every piece is still regular at $d\equiv2\bmod4$, but
the period sum $G_d$ of the tails is no longer identically zero. This isolates the step ``$G_d\equiv0$'' of
Proposition~\ref{prop:caseC}, and the control fails exactly there: there are $58$ triples $(K,M,d)$ with
$d\equiv2\bmod4$ and $K\le12$ in which $\Delta_{K,\tau}$ has a pole ($34$ at $d=2$, $21$ at $d=6$, $3$ at $d=10$), and in
none of them does the pole order exceed $(M-d)_+$; that value is attained in $48$ of the $58$. In $79$ of $300$ triples
some monomial entry acquires a simple pole.
\end{remark}

\begin{remark}[Exact checks]\label{rem:checks}
\emph{Integrality.} $P_K\in\ZZ[X]$ in all cases computed: for $\chi_{-3}$, $252$ cases ($b\in\{2,3,5,10\}$, $12\le K\le32$,
$M\in\{\lfloor3K/4\rfloor,\lfloor7K/8\rfloor,K\}$) and $330$ further cases; for $\chi_{-4}$, $164$ cases ($b\in\{2,3,5,6,7,10\}$, $K$
up to $44$). It is never integral without the cyclotomic factor; for $\chi_{-4}$ it is never integral with the case-A
factor alone.

\emph{Exact pole orders.} With the formal parameter, the exact $\Phi_d$-orders of $\Delta_{K,\tau}$ never exceed
$\Eb(d)$: for $\chi_{-3}$ in $2627$ triples ($K\le14$), with the bound attained in $2442$; for $\chi_{-4}$ in $2910$ triples
($K\le13$), with $0$ violations in all three cases and no pole at any $d\equiv2\bmod4$ ($747$ triples). Independent
implementations, written separately and using modular arithmetic, agree ($1046+605$ triples for case B of $\chi_{-3}$; $720$ triples and targeted
large clusters for case B of $\chi_{-4}$, where the predicted residue value at $j+k=m-3$ was matched in $201$ of $201$
cases; $646$ triples for case A of $\chi_{-4}$).

\emph{Readings at primes.} The exponents of primes $p\,\|\,\Phi_d(b)$ that divide no other $\Phi_n(b)$ in range are
lower bounds for the true pole orders; $7509$ such readings for $\chi_{-3}$ and $5527$ for $\chi_{-4}$ show no violation,
with equality in $6803$ and $5204$. The strict readings occur only at small $d$.
\end{remark}

\begin{remark}[Bounds of the type of \cite{KriX3} for $\chi_{-4}$]\label{rem:X3typeD4}
With the case-B bound $W_B(d)+\rho_d$ at odd $d$ (no cap) and the cluster cost $W_B(d)$ at $d\equiv2\bmod4$, the same
Abel summation gives a $\chi_{-4}$ margin of $+0.0134$ at $\lambda=\frac45$, and of about $+0.0132$ at the best
$\lambda\approx0.78$ (direct sums with Richardson extrapolation on a grid of $\lambda$): the argument does not close.
The gain of $0.0166$ at $\lambda=\frac45$ has two sources.
\begin{itemize}
\item The cap $\Eb(d)\le K$ at odd $d$, from step (B1) of case B$_4$ (every entry has at most a simple pole; no symmetry
is used). It lowers the cost of case B from $\frac{\lambda^3}{36}+\frac{2(2-\lambda)^3}{3\pi^2}=0.1309$ to
$0.1179$, a gain of about $0.0131$.
\item Case C: no pole at $d\equiv2\bmod4$, instead of $W_B(d)$, which would cost $\frac{\lambda^3}{144}=0.0036$.
\end{itemize}
The double zero (B2) contributes nothing beyond $W_B(d)$ when $M\le K$ (Remark~\ref{rem:buys}). Direct summation at
$K=4000$, $\lambda=\frac45$, with case C charged $0$, gives the margin $-0.003044$ both for $\min(K,(M-2d)_++\rho_d)$
and for $\min(K,W_B(d)+\rho_d)$ at odd $d$ (identical, as \eqref{eq:buys} predicts); $+0.0100$ for $W_B(d)+\rho_d$
without the cap; and $+0.0135$ for $\min(K,(M-d)_++\rho_d)$, the bound the argument gives without the symmetry. With case
C charged $W_B(d)$, the uncapped bound gives $+0.0136$. [Numerical]

For $\chi_{-3}$ the cap would help in the same way. At $3\nmid d$ the tails are regular, and the fixed-centre basis and
the interpolation of Lemma~\ref{lem:interp} should apply as they stand, so step (B1) would give $\Eb(d)\le K$ there.
Combined with the bound $W_B(d)+\rho_d$ proved in case B$_3$, this would give $\min(K,W_B(d)+\rho_d)$ at $3\nmid d$, and
a margin of about $0.0357$ at $\lambda=\frac78$ instead of $0.0190$ [Proof sketch; the margin is Numerical]. We do not
use this.
\end{remark}

\begin{remark}[Where the margin is lost]
For $\chi_{-4}$, case A at $x\ge1$ (orders $M\le d\le4M$, where all poles are separate and only the tails are polar)
accounts for $58\%$ of $C_{D_{-4}}(\frac45)$. The measured pole orders lie below $\Eb(d)$ mainly at $4\mid d<M$; a sharper
case-A bound there would increase the margin. For both characters, the gap between the certified and the primitive
normaliser is $0.027$--$0.035$ ($\chi_{-3}$) and $0.009$--$0.012$ ($\chi_{-4}$) in units of $K^3\log b$ at $K\approx20$--$44$.
\end{remark}

\subsection*{Use of AI tools}
This work was carried out with substantial assistance from AI systems (Anthropic's Claude models), which were used to
search the literature, to develop and check the proofs, to run the numerical checks and to draft this text. The author
directed the project and is responsible for its content.

\bibliographystyle{amsplain}
\bibliography{refs}

@article{KRZ06,
  author  = {Krattenthaler, C. and Rivoal, T. and Zudilin, W.},
  title   = {S{\'e}ries hyperg{\'e}om{\'e}triques basiques, $q$-analogues des valeurs de la fonction z{\^e}ta et s{\'e}ries
             d'{E}isenstein},
  journal = {J. Inst. Math. Jussieu},
  volume  = {5},
  number  = {1},
  year    = {2006},
  pages   = {53--79},
}

@article{JM10,
  author  = {Jouhet, F. and Mosaki, E.},
  title   = {Irrationalit{\'e} aux entiers impairs positifs d'un $q$-analogue de la fonction z{\^e}ta de {R}iemann},
  journal = {Int. J. Number Theory},
  volume  = {6},
  number  = {5},
  year    = {2010},
  pages   = {959--988},
  doi     = {10.1142/S1793042110003332},
  note    = {arXiv:0712.1762},
}

@article{JM11,
  author  = {Jouhet, F. and Mosaki, E.},
  title   = {Diophantine properties for $q$-analogues of {D}irichlet's beta function at positive integers},
  journal = {Trans. Amer. Math. Soc.},
  volume  = {363},
  number  = {3},
  year    = {2011},
  pages   = {1533--1554},
  doi     = {10.1090/S0002-9947-2010-05236-5},
  note    = {arXiv:0811.4287},
}

@article{Bor91,
  author  = {Borwein, P. B.},
  title   = {On the irrationality of $\sum 1/(q^n+r)$},
  journal = {J. Number Theory},
  volume  = {37},
  year    = {1991},
  pages   = {253--259},
}

@article{PVA07,
  author  = {Postelmans, K. and Van Assche, W.},
  title   = {Irrationality of $\zeta_q(1)$ and $\zeta_q(2)$},
  journal = {J. Number Theory},
  volume  = {126},
  year    = {2007},
  pages   = {119--154},
}

@misc{UPL,
  author  = {{uplift-universal-inc}},
  title   = {Irrationality of the {L}ambert-series value $\zeta_{1/p}(3)$},
  note    = {unrefereed AI-assisted research draft with Lean formalisation, version 0.3.0-two-proofs, 2026-10-12,
             \url{https://github.com/uplift-universal-inc/qzeta_3-irrationality} (commit d12d56f)},
}

@misc{UPLC,
  author  = {{uplift-universal-inc}},
  year    = {2026},
  title   = {Irrationality of the $q$-{C}atalan value $\beta_{1/p}(2)$},
  note    = {unrefereed AI-assisted research draft with Lean formalisation, 2026-10-12,
             \url{https://github.com/uplift-universal-inc/q-catalan-irrationality} (commit 92b487d)},
}

@misc{TH639,
  author       = {{twinheterodox}},
  title        = {A weighted reciprocal {L}ucas sum lies outside $\mathbb{Q}(\sqrt5)$},
  howpublished = {Hexagon 2611.00639v1, \url{https://hexagonmath.org/abs/2611.00639v1}; unrefereed, AI-generated},
  year         = {2026},
}

@misc{TH942,
  author       = {{twinheterodox}},
  title        = {Higher weighted {L}ucas sums and even $q$-beta values},
  howpublished = {Hexagon 2611.00942v1, \url{https://hexagonmath.org/abs/2611.00942v1}; unrefereed, AI-generated},
  year         = {2026},
}

@misc{Kri26,
  author  = {Krisman, S.},
  title   = {The sum of the reciprocal cubes of the {F}ibonacci numbers is irrational},
  howpublished = {Hexagon 2611.00473v1, \url{https://hexagonmath.org/abs/2611.00473v1}; Lean formalisation at
                  \url{https://github.com/telaviv/fibonacci-zeta3-irrationality}},
  year    = {2026},
}

@misc{KriL,
  author  = {Krisman, S.},
  title   = {The reciprocal cube sums of {L}ucas sequences of quadratic units are irrational},
  howpublished = {Hexagon 2611.00491v2, \url{https://hexagonmath.org/abs/2611.00491}; Lean formalisation at
                  \url{https://github.com/telaviv/lucas-zeta3-irrationality}},
  year    = {2026},
}

@misc{KriB,
  author  = {Krisman, S.},
  title   = {The series $\sum_{n\ge1}b^{3n}/(b^{2n}-1)^3$ is irrational for every integer $b\ge2$},
  howpublished = {Hexagon preprint hexagon:2612.00128v1, \url{https://hexagonmath.org/abs/2612.00128v1}; Lean formalisation at \url{https://github.com/telaviv/lucas-b-irrationality}},
  year    = {2026},
}

@misc{KriX3,
  author  = {Krisman, S.},
  title   = {The series $\sum_{m\ge1}m\,b^m/(b^{2m}+b^m+1)$ is irrational for every integer $b\ge2$},
  howpublished = {Hexagon preprint hexagon:2612.00428v1, \url{https://hexagonmath.org/abs/2612.00428v1}},
  year    = {2026},
}

@misc{TH644,
  author       = {{twinheterodox}},
  title        = {A signed sum of reciprocal {F}ibonacci squares},
  howpublished = {Hexagon 2612.00644v1, \url{https://hexagonmath.org/abs/2612.00644v1}; unrefereed, AI-generated, no Lean
                  formalisation},
  year         = {2026},
}

@article{HM16,
  author  = {Hamieh, A. and Murty, M. R.},
  title   = {A note on $q$-analogues of {D}irichlet {$L$}-functions},
  journal = {Int. J. Number Theory},
  volume  = {12},
  number  = {3},
  year    = {2016},
  pages   = {765--773},
  doi     = {10.1142/S1793042116500494},
}

@book{DS05,
  author    = {Diamond, F. and Shurman, J.},
  title     = {A First Course in Modular Forms},
  series    = {Graduate Texts in Mathematics},
  volume    = {228},
  publisher = {Springer},
  address   = {New York},
  year      = {2005},
}

@article{Nes96,
  author  = {Nesterenko, Yu. V.},
  title   = {Modular functions and transcendence questions},
  journal = {Sb. Math.},
  volume  = {187},
  year    = {1996},
  pages   = {1319--1348},
}

@book{HW,
  author    = {Hardy, G. H. and Wright, E. M.},
  title     = {An Introduction to the Theory of Numbers},
  edition   = {6th},
  publisher = {Oxford University Press},
  year      = {2008},
}

\end{document}